\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.04in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype,xcolor,tikz}
\definecolor{ink}{HTML}{154F65}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={What short sequences can hide in a contractive recurrent network},pdfauthor={Kunal Tyagi}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}

\newcommand{\C}{\mathbb C}

\newcommand{\eps}{\varepsilon}

\newcommand{\ii}{\mathrm i}
\newcommand{\Rea}{\operatorname{Re}}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\lgp}{\log_+}

\allowdisplaybreaks[1]
\definecolor{rust}{HTML}{9A4628}

\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\cL}{\mathcal L}

\newcommand{\dz}{\frac{\dd t}{2\pi}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Hh}{H^2}
\newcommand{\Pp}{\mathcal P}
\title{\bfseries What short sequences can hide in a\\contractive recurrent network}
\author{Kunal Tyagi\\[2pt]\small\href{mailto:hello.jay.tyagi@gmail.com}{\texttt{hello.jay.tyagi@gmail.com}}}
\date{30 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We ask how accurately short sequences determine the part of a linear recurrent network's impulse response that persists forever. The real transition is a contraction with one eigenvalue at $1$ and all others of modulus at most a fixed $\tau\in(0,1)$. Input and readout have unit norm. With $D$ observed lags and $D$ stable states, an exactly zero response can conceal a limiting coefficient asymptotic to $2\pi/\log D$. Allowing error $\eps$ changes the effective dimension in this formula to $D/(1+\log_+(\eps\gamma^{-D}))$, where $\gamma=(1-\tau)/(1+\tau)$. We prove the leading constant uniformly when the effective dimension diverges and determine when a constant signal can be hidden. This yields a sharp small-effect testing exponent under forced resets. For unrestricted exact training responses the answer changes. For any fixed cap above or equal to an explicit threshold near $0.630$, the minimax error at the last ambiguous lag $2D-1$ is asymptotic to $\pi/\log D$. We obtain the leading constant throughout the transition to identifiability. The threshold is sharp if one stable block of the two competing models is normal. For caps at or above this threshold and any fixed ratio of training length to state width between one and two, minimal networks can agree exactly on all training inputs and disagree by a constant at every sufficiently late lag.
\end{abstract}

\section{Two extrapolation questions}
Reset a scalar-input linear recurrent network to $x_{-1}=0$, and run
\[
 x_t=A x_{t-1}+b u_t,\qquad y_t=c^\top x_t,
 \qquad h_j=c^\top A^j b.
\]
Every input and output experiment of length at most $m+1$ is determined by $h_0,\ldots,h_m$, since $y_t=\sum_{j=0}^t h_j u_{t-j}$. An impulse recovers these coefficients in one noiseless experiment. The coefficient $p=\lim_{j\to\infty}h_j$ measures permanent memory. It is also the limiting slope of the response to a constant unit input.

Take independent choices of real unit vectors $b,c$, with no tying constraint. The real matrix $A$ has operator norm at most one, a simple eigenvalue at one and remaining eigenvalues of modulus at most $\tau<1$. We fix $0<\tau<1$ unless we explicitly consider the nilpotent case. In an adapted orthonormal basis,
\[
 A=1\oplus T,\qquad \|T\|\le1,\qquad \rho(T)\le\tau,\qquad
 p=b_0c_0.
\]
Indeed, a unit fixed vector is also fixed by $A^\top$ by equality in Cauchy--Schwarz. Write $D$ for the dimension of $T$. The state width is $D+1$. We use Euclidean and induced operator norms throughout. The transition bounds individual impulses. A constant input can produce unbounded output.

\paragraph{What can be hidden near zero?}
First set $D=m+1$, the smallest stable width permitting a positive $p$ with an exactly zero prefix, as proved below. For $0\le\eps\le1$ put
\[
 \Pp_D(\eps)=\max\left\{|p|:\max_{0\le j<D}|h_j|\le\eps\right\}.
\]
Compactness gives the maximum. This equals the minimax absolute error for the signed $p$ conditional on seeing a vector of zeros with coordinate errors bounded by $\eps$. The estimate zero suffices and reversing $c$ gives the matching two choices of sign. Logs are natural, $\lgp x=\max(0,\log x)$ and $\lgp 0=0$.

\begin{theorem}[Precision law]\label{precision}
Fix $0<\tau<1$. Define
\[
 \gamma=\frac{1-\tau}{1+\tau},\qquad
 B=1+\lgp(\eps\gamma^{-D}),\qquad h=1+\lgp(D/B).
\]
Uniformly in $\eps$,
\begin{equation}\label{law}
 \Pp_D(\eps)^{-1}=\frac{\lgp(D/B)}{2\pi}
       + O_\tau(\log(eh)),\qquad
 \Pp_D(\eps)^{-1}\asymp_\tau h .
\end{equation}
For $\eps\le C\gamma^D$ the additive remainder is $O_{\tau,C}(1)$. The same estimates hold when the constraint is strengthened to $\sum_{j<D}|h_j|\le\eps$. The lower constructions for $\Pp_D$ have $|h_j-p|\le e^{-c_\tau D}$ for every $j\ge C_\tau D$ and all sufficiently large $D$.
\end{theorem}

In particular $\Pp_D(\eps_D)\to0$ exactly when
$\limsup_D\eps_D^{1/D}\le\gamma$. This includes the boundary with arbitrary subexponential multipliers. At $\eps_D=\gamma^D\exp(D^\beta)$, $0<\beta<1$, the maximum is asymptotic to $2\pi/((1-\beta)\log D)$. The formula describes an asymptotic regime. For $D=256$ its leading zero-error approximation already exceeds one, and the explicit example at $\tau=1/2$ attains about $0.369$.

\paragraph{What if the training response is arbitrary?}
Let $R_{m,D}$ be the minimax absolute error in estimating signed $p$ from an arbitrary \emph{exact} vector $(h_0,\ldots,h_m)$. It is half the largest gap between two feasible coefficients with identical training vectors. Take the midpoint of the extreme consistent values for the upper bound. The triangle inequality proves the lower bound even for randomized estimates with expected absolute loss.

\begin{theorem}[Exact ambiguity]\label{pairs}
Put
\[
 \tau_*=\frac{\sqrt{9+6\sqrt3}-1}{\sqrt{9+6\sqrt3}+1}.
\]
For $\tau_*\le\tau<1$,
\begin{equation}\label{prate}
 R_{m,D}\asymp_\tau\frac1{1+\log(2D/(2D-m))}\quad(0\le m<2D),
 \qquad R_{m,D}=0\quad(m\ge2D).
\end{equation}
More precisely, with $H=2D/(2D-m)$ for $m<2D$,
\begin{equation}\label{sharpair}
 R_{m,D}^{-1}=\frac{\log H}{\pi}+O_\tau\big(\log(e(1+\log H))\big).
\end{equation}
For every fixed $0<\tau<1$ the corresponding one-sided estimates hold, namely $R_{m,D}=O_\tau((1+\log H)^{-1})$ and $R_{m,D}^{-1}\ge\pi^{-1}\log H-O_\tau(\log(e(1+\log H)))$ for $m<2D$. Fix $1/2<\alpha<1$ and put $D=\lceil\alpha m\rceil$. For $\tau\ge\tau_*$ there are constants $c,C>0$ depending on $\alpha,\tau$ such that for all large $m$ two minimal systems in this class satisfy
\begin{align*}
 h^{(1)}_j&=h^{(2)}_j,\quad |h^{(1)}_j|\le e^{-cm}\quad (0\le j\le m),\qquad h^{(1)}_0=0,\\
 p_1-p_2&\ge c,\qquad h^{(1)}_j-h^{(2)}_j\ge c\quad (j\ge Cm).
\end{align*}
Both persistent coefficients are positive. Input and readout can be the same prescribed orthonormal pair in both systems. Minimality means least possible state dimension for the whole impulse sequence. For every prescribed $0<\tau<1$ the conclusion holds for some $\alpha\in(1/2,1)$. If $m\ge2D$, equality through $m$ implies equality forever.
\end{theorem}
Thus for any fixed cap $\tau\ge\tau_*$ and any fixed limiting ratio $(m+1)/(D+1)\in(1,2)$ the error can stay bounded away from zero. The upper bound forces the gap to vanish when the ratio itself tends to two. Padding stable blocks shows $R_{m,m+1}\asymp_\tau1$ for any fixed positive cap, despite $\Pp_{m+1}(0)\to0$. Subtracting two systems can double the stable dimension.

The threshold $\tau_*$ is sharp for comparing a normal stable block with a general one. Theorem~\ref{normalcap} constructs the pairs above with one normal block. Below $\tau_*$ the gap in this subclass is exponentially small at all fixed ratios sufficiently close to two. For two general blocks we prove that obstruction when $\tau+\tau^2+\tau^3<1$, leaving an interval of caps unresolved. At $m=2D-1$, using the single-system estimate on the difference alone would lose a factor of two in the leading constant.

\paragraph{Testing under a time limit.}
Fix $0<s\le1$ and one unknown system for the entire experiment. Suppose each trial starts at zero and ends after at most $D$ time steps, with $D$ stable states. At each step a control $|u_t|\le1$ is followed by the scalar output plus fresh independent standard Gaussian noise. Controls and resets may be chosen adaptively. Let $N_D(s)$ be the minimum number of observed steps needed for both testing errors to be at most $1/3$, under the identically zero response versus $|p|\ge s$. Write $N_D(s)=\infty$ for impossibility.

\begin{corollary}\label{test}
Fix $0<\tau<1$. For any fixed $c>0$ with $c\ne2\pi$, at $s=c/\log D$ the test is impossible for all large $D$ if $c<2\pi$. For $c>2\pi$,
\[
 \log N_D(c/\log D)=2D\log(1/\gamma)-D^{\,1-2\pi/c+o(1)} .
\]
For fixed effects define $a_-(s)$ and $a_+(s)$ as the limit inferior and superior of $D^{-1}\log N_D(s)$ as $D\to\infty$. Then as $s\downarrow0$,
\[
 2\log(1/\gamma)-a_\pm(s)=\exp\big(-2\pi/s+O_\tau(\log(1/s))\big).
\]
\end{corollary}
In particular both exponential bases tend to $\gamma^{-2}$. Near $s=1/2$ the picture is different. Theorem~\ref{half} gives $N_D(1/2)\asymp_\tau D^{4/7}$ with matching bounds on both sides. We leave open whether the two exponents agree for each small fixed $s$. The null may have a degenerate realization. The two minimal systems in Theorem~\ref{pairs} address an independent question.

\section{Prior results and the role of the spectral assumption}

\paragraph{Finite identifiability.}
Classical realization theory tests equality by finitely many Markov parameters~\cite[Sec.~6.6]{sontag}. The factor two is already explicit in the linear RNN literature. Cohen-Karlik et al.~\cite[Lemma A.1]{ck23} give two width-$n$ diagonal models agreeing at lags $0,\ldots,2n-2$ and disagreeing at $2n-1$ via atomic moment matching~\cite{wu}. Distinct atoms with positive weights already give minimal models with unit tied vectors. Their earlier work~\cite{ck22} includes nonextrapolation from a memoryless teacher, a recurrence argument and a cyclic example. Neither minimality alone nor a discrepancy at a single later time captures Theorem~\ref{pairs}. For example, send $e_i$ to $e_{i+1}$ for $i<n-1$ and $e_{n-1}$ to $\pm e_0$. With input $e_0$ and readout $e_{n-1}$ the two variants have a common unit pulse at $n-1$ and gap two at $2n-1$. All their eigenvalues lie on the unit circle.

\paragraph{Symmetric transitions.}
Li and Mo~\cite{li} extrapolate Markov parameters using Chebyshev approximation under real diagonalizability with control by spectral weights. For self-adjoint contractions with unit vectors, the total absolute weight is at most one. A simple comparison quantifies the distinction. For $x=\cos t$, $x^J=\E\cos(Z_Jt)$ where $Z_J$ is a $J$-step symmetric random walk. Retaining only $|Z_J|\le m$ gives a polynomial of degree at most $m$ with uniform error at most $2\exp(-m^2/(2J))$ on $[-1,1]$. Applying it to two self-adjoint contractions agreeing through $m$ gives
\[
 |h_J^{(1)}-h_J^{(2)}|\le 4\exp(-m^2/(2J)).
\]
This vanishes exponentially at every fixed multiple of the training length. In our setting even for normal $T$ with complex spectrum the stable contribution has absolute value at most $\tau^J$. If both stable blocks are normal and the responses agree at lag $m$, then $|p_1-p_2|\le 2\tau^m$. Thus a lasting constant gap requires nonnormality in at least one block.

\paragraph{Observation model.}
The spectral filtering guarantees of Marsden et al.~\cite{marsden} concern online regret on continuing sequences. Buitrago and Gu~\cite{buitrago} study state coverage and initialization. Arbitrary state initialization and uninterrupted trajectories change the experiment here. Exponential difficulty in state identification and sensitivity to poor excitation or observability are established subjects~\cite{tp,bakshi,jedra}. Active noisy queries also occur in minimax filter norm estimation~\cite{tu}. Corollary~\ref{test} concerns a scalar response at a known pole under a reset constraint. Our lower bound permits unlimited computation. It gives no conclusion about the typical solution of gradient descent.

For the copy task, Fran\c{c}ois, Orvieto and Bach~\cite[preprint, Theorem~2]{francois} bound the error of approximating a delay under white noise. Here the data are short experiments with two models whose responses can be identical, and the target is permanent memory. Their use of Blaschke products illustrates the role of phase in delay problems. Borichev, Fouchet and Zarouf~\cite{bfz} study Fourier coefficients of powers of a fixed finite Blaschke product. Section~\ref{phase} uses a local phase comparison for two products whose zeros can vary with the dimension.

\paragraph{Mathematical route.}
The multipliers lemma of Claude (Anthropic)~\cite[Lemma 3.1]{isp} motivated the finite cancellation argument. There the product of factors, including prescribed factors $1-z$ and $1+z$, equals $1$ modulo $z^d$. A truncated fractional power supplies the remaining factors. The formal logarithm then cancels the first $d-1$ power sums. For an impulse response one can vary the numerator as well. At the smallest width, clearing a prescribed denominator forces that numerator, and splitting a modified generating series gives a realization with controlled norms. No infinite-dimensional conclusion of~\cite{isp} is needed. Constrained shift comparisons, rational inner functions and extremal resolvents are classical tools~\cite{bc,sz}. The quantitative problem here is to optimize the persistent coefficient subject to finite data, a dimension constraint and two unit vectors. The key steps are an analytic test with vanishing odd moments and a rational projection that changes the observed coefficients exponentially less than the internal moments.

\section{Normalization and exact benchmarks}\label{basics}

By reversing $c$ assume $p>0$ when studying $\Pp_D$. Put $u=b_{\rm st}/\sqrt p$, $v=-c_{\rm st}/\sqrt p$ for the stable components. Then
\begin{equation}\label{normal}
 h_j=p(1-v^\top T^j u),\qquad K=\|u\|\|v\|
 =\frac{\sqrt{(1-b_0^2)(1-c_0^2)}}p\le\frac{1-p}p.
\end{equation}
Conversely rescale nonzero $u,v$ reciprocally so both norms are $\sqrt K$. Taking $p=1/(1+K)$, $b=\sqrt p(1,u)$ and $c=\sqrt p(1,-v)$ gives unit vectors. Exact hiding requires $v^\top T^j u=1$ through $m$. If $D\le m$, applying the characteristic polynomial of $T$ to the first $D+1$ moments gives its value at one equal to zero, impossible. Throughout let $S_D$ be the forward shift on $e_0,\ldots,e_{D-1}$ with $S_De_{D-1}=0$.

\begin{proposition}\label{simpler}
At $D=m+1$, under $\|T\|\le\tau$ the maximum hidden coefficient at zero is $\tau^m/(1+\tau^m)$. Under nilpotence and $\|T\|\le1$ it is $1/(1+G_m)$, where
\[
 a_j=4^{-j}\binom{2j}{j},\qquad G_k=\sum_{j=0}^k a_j^2=\pi^{-1}\log(k+1)+O(1).
\]
In both classes these values also equal the respective $R_{m,D}$. More generally for nilpotent contractions and $L=D-m\ge1$, write $D=qL+s$, $0\le s<L$. The minimum $K$ for exact hiding satisfies
\[
 G_{q-1}\le\min K\le G_{q-1}+(s/L)a_q^2 .
\]
\end{proposition}

\begin{proof}
If $\|T\|\le\tau$ then $K\tau^m\ge1$. Construct unit vectors $w_0,\ldots,w_m$ with Gram matrix $(\tau^{|i-j|})$ by starting at $e_0$ and taking $w_{j+1}=\tau w_j+\sqrt{1-\tau^2}\,e_{j+1}$. The isometry $w_j\mapsto w_{j+1}$ for $j<m$ extends to an orthogonal $U$ in this dimension. With $T=\tau U$, $u=w_0$ and $v=\tau^{-m}w_m$ all required moments equal one.

For nilpotence take $T=S_D$, $u_i=a_{\lfloor i/L\rfloor}/\sqrt L$ and reverse $u$ for $v$. The generating series for $u$, truncated after degree $D-1$, is
\[
 \frac{(1-z^L)^{1/2}}{\sqrt L(1-z)} .
\]
The square of the untruncated series has coefficient one from degree $L-1$ onward. Taking coefficient $D-1-j$ gives $v^\top S_D^j u=1$ through $m$. Squaring and summing the entries of $u$ gives the stated cost.

For the opposite inequality we use the extremal function for Landau's partial sum constants~\cite{landau}. Only its first $q$ coefficients enter the matrix argument below. For any stable contraction the embedding
\begin{equation}\label{embed}
 x\longmapsto \big((I-T^*T)^{1/2}T^j x\big)_{j\ge0}
\end{equation}
is isometric by telescoping squared norms and intertwines $T$ with the backward shift. In the nilpotent case only $D$ slots are needed, giving $\|f(T)\|\le\|f(S_D)\|$ for real polynomials. In general $\|f(T)\|\le\sup_{|z|=1}|f(z)|$ since the forward shift is multiplication by $z$ on square-summable analytic series. The circle bound also holds for complex coefficients, by complexifying the space and conjugating coefficients upon adjunction, and extends to absolutely summable power series.

Put $A_q(z)=\sum_{j<q}a_j z^j$ and let $B_q$ be the truncation through degree $q-1$ of $z^{q-1}A_q(1/z)/A_q(z)$. The denominator has no zero on the closed disk by Hurwitz's argument as reported by Landau~\cite[\S4]{landau}. In $(1-z)A_q(z)$ all coefficients after the constant are negative and their absolute values sum to one, so only $z=1$ can give equality, and $A_q(1)>0$. The ratio has unit modulus on the circle. Compressing its isometric multiplication to the first $q$ coefficients gives $\|B_q(S_q)\|\le1$. Also $A_q^2\equiv(1-z)^{-1}\pmod {z^q}$, so
\[
 B_q(1)=[z^{q-1}] B_q A_q^2=G_{q-1}.
\]
The polynomial $f(z)=z^s B_q(z^L)$ has degree at most $m$. In $f(S_D)$ the shift by $s$ leaves a truncation of length $qL$, split into $L$ chains of length $q$. Thus $G_{q-1}=v^\top f(T)u\le K$. Stirling's formula yields the estimate for $G_k$.

Finally for either constraint at $D=m+1$, comparing two equal prefixes with a polynomial $f$ of degree at most $m$ gives
\[
 |p_1-p_2|\,|f(1)|\le (2-|p_1|-|p_2|)\max_i\|f(T_i)\|.
\]
Take $f(z)=z^m$ in the first class and $B_D$ in the second. Use $|p_1|+|p_2|\ge|p_1-p_2|$. Opposite signs of the same zero-prefix example attain the bounds.
\end{proof}

For instance a nilpotent contraction at $D=2m$ can hide exactly $4/9$. At $D=m+1$ the leading constant for its reciprocal is twice that allowed by any fixed positive spectral cap. Thus the error term in Theorem~\ref{precision} cannot be uniform down to zero cap.

\paragraph{Equivalence with worst-case GMRES.}
The nilpotent value in Proposition~\ref{simpler} at $D-m$ dividing $D$ already follows from results on the generalized minimal residual method. For a fixed $T$ let $\psi_m(I-T)$ denote the largest relative residual norm after $m$ steps, maximizing over unit initial residuals $x$. Orthogonal projection gives
\begin{align*}
 \psi_m(I-T)&=\max_{\|x\|=1}\operatorname{dist}
      \big(x,\operatorname{span}\{(I-T)^j x:1\le j\le m\}\big)\\
 &=\max\{|y^\top x|:\|x\|=1,\ \|y\|\le1,\ 
                   y^\top T^jx=y^\top x,\ 1\le j\le m\}.
\end{align*}
The second equality uses the triangular change of polynomial basis between $(1-z)^j$ and $z^j-1$, $1\le j\le m$. Hence the minimal product for constant moments one is the reciprocal of $\psi_m(I-T)$, with infinite cost for zero residual. If $W_{m,N}$ is the maximum of $\psi_m(I-T)$ over stable contractions of size $N$ with spectral radius at most $\tau$, then
\[
 \Pp_{m+1,N}(0)=W_{m,N}/(1+W_{m,N})\qquad(m<N).
\]
Thus Theorem~\ref{more} also computes $W_{m,N}^{-1}$ up to its stated additive error. For the shift $S_D$, $I-S_D$ is orthogonally similar to a Jordan block at one. Tich\'y, Liesen and Faber~\cite[Corollary~5.6]{tlf} give both the worst-case and ideal residual $1/G_{q-1}$ when $D-m$ divides $D$. The ideal residual minimizes the polynomial operator norm. By the shift comparison in~\eqref{embed} this also bounds every nilpotent contraction. The half-width case and a related short-prefix calculation appear in Tich\'y and Liesen~\cite{tl}. The positive-cap problem includes matrices outside this Jordan family.

\section{A single estimate for spare states and imperfect data}\label{analysis}

It helps to allow more states than observations. In this section $N$ denotes a stable dimension, $n=m+1\le N$ the number of observed coefficients and $k=N-n$. For $0<\tau<1$ fixed, write
\begin{equation}\label{extra}
 B_0=1+\lgp(\eps\gamma^{-N}),\qquad B=k+B_0,\qquad
 h=1+\lgp(N/B).
\end{equation}
Let $\Pp_{n,N}(\eps)$ use the same definition as $\Pp_D$ with these two dimensions.
\begin{theorem}\label{more}
Uniformly for $1\le n\le N$ and $0\le\eps\le1$,
\[
 \Pp_{n,N}(\eps)^{-1}=\frac{\lgp(N/B)}{2\pi}
      +O_\tau(\log(eh)),\qquad \Pp_{n,N}(\eps)^{-1}\asymp_\tau h .
\]
Both conclusions hold for a summed absolute error constraint as well.
\end{theorem}
The two resources enter additively inside the logarithm. For example, at precision $\gamma^N$ leaving $N^\beta$ stable states beyond the observed length has the same leading effect as admitting errors of size $\gamma^N\exp(N^\beta)$ with no spare states, for fixed $0<\beta<1$.

\subsection{The interpolation constraint}

Suppose the first $n$ coefficients of
\[
 F(z)=v^\top(I-zT)^{-1}u,\qquad Q(z)=\det(I-zT)
\]
are within $\eps$ of a constant $d\in[0,1]$, with $\|u\|\|v\|\le1$. This convention absorbs the factor $p$ of~\eqref{normal} into the stable vectors. Thus one can take $d=p$ and the product of the stable norms at most $1-p$. The same statement applies to half the difference of two stable responses by taking a direct sum, scaling the two vectors by $1/\sqrt2$ and choosing their signs. This gives $N=2D$ and $d=|p_1-p_2|/2$ for equal training prefixes.

Write $E(z)=\sum_{j<n}([z^j]F-d)z^j$, and use $[\cdot]_{<n}$ for truncation to degrees below $n$. The polynomial $QF$ has degree at most $N-1$. The first $n$ coefficients of $(QF-[QE]_{<n})/Q$ are all equal to $d$. Therefore, for a polynomial $P$ of degree at most $k$,
\begin{equation}\label{free}
 d-(1-z)(F-E)=\frac{z^n Q(1)}{Q(z)}
 \left(P(z)+(1-z)\frac{U(z)}{Q(1)}\right),\qquad
 U=z^{-n}[QE]_{\ge n}.
\end{equation}
Indeed $dQ-(1-z)(QF-[QE]_{<n})$ vanishes to order $n$ at zero and has degree at most $N$. Divide by $z^n Q(1)$ to get $P$, with $P(1)=d$. When $n=N$ and $E=0$ the entire response is forced,
\[
 F=d F_0,\qquad F_0(z)=\frac{1-z^N Q(1)/Q(z)}{1-z}.
\]
The free polynomial in~\eqref{free} records the numerator freedom remaining after clearing the denominator and imposing the interpolation constraints. A specific matrix may impose further restrictions.

The real axis gives a strong resolvent estimate, but interpolating $P(e^{-\ii x/N})$ from the diameter into a disk of radius $\rho=\sqrt{NB}$ costs a factor $\exp(O_\tau(B))$. Splitting the disk along its real diameter lets us use the resolvent estimate as boundary data on both halves. After removing the linear growth, the semicircle contributes only $O_\tau(B|x|/\rho)$ to the logarithmic bound near the origin, which explains the smaller radius $\rho/B$.

\begin{lemma}[Local control]\label{local}
Let $L=\sqrt{N/B}$ be sufficiently large depending on $\tau$. Use $z=e^{-\ii x/N}$ and define
\[
 g=\frac1N\left(n+\sum_\lambda\frac{\lambda}{1-\lambda}\right),
 \qquad Y(x)=e^{\ii gx}\{d-(1-z)(F(z)-E(z))\}.
\]
Eigenvalues include multiplicities. Then $1/3\le g\le(1-\tau)^{-1}$, $Y(0)=d$, and
\[
 |Y(x)|\le C_\tau(1+|x|)\qquad (x\in\C,\ |x|\le L).
\]
\end{lemma}

\begin{proof}
For a conjugate pair the sum is real, and the real part of $1/(1-\lambda)$ lies between $1/(1+\tau)$ and $1/(1-\tau)$. Since $k/N\le L^{-2}$, this gives the claim on $g$. On $|x|\le c_\tau N$ in the complex plane, Taylor expansion yields
\[
 e^{\ii gx}z^n Q(1)/Q(z)=\exp\!\left(O_\tau(|x|^2/N)\right).
\]
Here and below a complex $O$ bounds modulus. Take $c_\tau$ small enough that $\tau|z|$ stays bounded away from one and $|z-1|\le2$. Each logarithmic factor has second derivative $O_\tau(N^{-2})$ with respect to $x$, and the constant and linear terms cancel.

On the real axis, $\|(I-zT)^{-1}\|\le2N/(1-\tau)$. To see this, triangularize $T$ unitarily and let $V=(I-zT)^{-1}$. Its diagonal is bounded by $1/(1-\tau)$ in modulus. Off the diagonal each upper entry is the corresponding entry of
$V+V^*-I=V^*(I-T^*T)V\succeq0$.
Nonnegative two-by-two principal minors bound those entries by $2/(1-\tau)$. The Frobenius norm suffices. Thus on the real interval $|Y(x)|\le C_\tau(1+|x|)$, using $|E|\le N\eps$.

For complex $x$ in the small disk we have $|U/Q(1)|\le2N\eps\gamma^{-N}$. When $|z|\le1$, use the absolute coefficient sum of $QE$, at most $N\eps(1+\tau)^N$. When $|z|\ge1$, write $U=z^{-n}(QE-[QE]_{<n})$. For the low part use the same sum. For the other use $|z^{-n}E|\le N\eps$ and
\[
 |Q(z)/Q(1)|\le(1+\tau|z-1|/(1-\tau))^N\le\gamma^{-N}.
\]
Put $\rho=\sqrt{NB}$. On the diameter $[-\rho,\rho]$,~\eqref{free} and the preceding estimates give $|P(e^{-\ii x/N})|\le C_\tau(1+\rho)\exp(C_\tau B)$.
The same estimate with a larger constant holds throughout $|x|\le\rho$. For $k\ge1$ interpolate $P$ in $z$ at the images of $k+1$ equally spaced real points of this diameter. Each numerator factor of a Lagrange weight is at most $C\rho/N$ in modulus, and the denominator product for node $i$ is at least
$(c\rho/(Nk))^k i!(k-i)!$. Summing the weights in modulus costs at most $C'^k$. For $k=0$ no interpolation is necessary. By~\eqref{free}, $|Y|\le C_\tau(1+\rho)\exp(C_\tau B)$ on this disk.

On the upper half disk take $Y(x)/(1-\ii x)$ and on the lower half take $Y(x)/(1+\ii x)$. The denominators have modulus at least $\rho$ on their respective semicircles. On the diameter the quotients are bounded. The log modulus is thus majorized on each half by the harmonic function
\[
 C_0+C_1B\left(\frac{\Rea(x^2)}{\rho^2}
                  +2\frac{|\operatorname{Im}x|}{\rho}\right)
\]
for suitable constants. The bracket is nonnegative on the diameter and at least one on each semicircle. Apply the maximum principle separately. Since $L=\rho/B$, the majorant is bounded on $|x|\le L$, proving the claim.
\end{proof}

\subsection{Extracting the logarithm}

We use a test supported near frequency zero. Its nonnegative frequencies act on $T$ and its negative frequencies pair to zero against $F$. A cutoff with vanishing moments prevents the free numerator in~\eqref{free} from destroying the constant.

For $2\le A\le\sqrt N$ and $J\ge20$ define
\begin{align*}
 \chi(t)&=(1-t^2)^8P_J(1-2t^2)\quad (|t|\le1),\qquad
 \chi(t)=0\quad (|t|>1),\\
 S(x)&=\int_0^b (1-y/b)\frac{\sin(yx)}{y}\dd y,\qquad b=1/8,\\
 W(t)&=-2\ii \chi(Nt/A)e^{\ii gNt}S(Nt),\qquad -\pi\le t\le\pi .
\end{align*}
Here $P_J$ is the Legendre polynomial normalized at one and $W$ is extended periodically. We will also use the case $J=0$ for the exact endpoint. The Legendre bound on $[-1,1]$ gives $|\chi|\le1$ and $\chi(0)=1$. Markov's polynomial inequality iterated on this interval gives $\|\chi^{(r)}\|_\infty\le C_r(1+J)^{2r}$ for $r\le6$, including the extension by zero. By the substitution $u=t^2$ and orthogonality,
\begin{equation}\label{orth}
 \int_0^1t^{2i+1}\chi(t)\dd t=0\qquad(i+8<J).
\end{equation}
The odd function $S$ satisfies $S'(x)=(1-\cos bx)/(bx^2)$ and tends to $\pi/2$ at positive infinity by the Dirichlet integral. Hence $|S|\le\pi/2$ and
$S(x)=(\pi/2)\sgn x+O(1/(1+|x|))$.

\begin{lemma}\label{witness}
For the function $F$ above and $g\ge1/3$,
\begin{equation}\label{budget}
 \left|\int_{-\pi}^{\pi}W(t) F(e^{-\ii t})\dz\right|
 \le \big(\pi+C(1+J)^{12}A^{-4}\big)\|u\|\|v\|.
\end{equation}
With $g$ also bounded above by a constant depending on $\tau$,
\begin{equation}\label{ideal}
 \frac{1}{2\pi}\int_{-A}^A -2\ii\chi(x/A)e^{\ii gx}S(x)
       \frac{1-e^{-\ii gx}}{\ii x}\dd x
 =\log A+O_\tau(1+\log(1+J)).
\end{equation}
\end{lemma}
\begin{proof}
The supremum norm of $W$ is at most $\pi$. Its Fourier coefficient at integer $l<0$ is bounded by
\[
 C(1+J)^{12}\frac{A^2}N
 (1+A(1/6+|l|/N))^{-6}.
\]
Indeed put $\widehat\chi(y)=\int\chi(t)e^{-\ii yt}\dd t$. Six integrations by parts give $|\widehat\chi'(y)|\le C(1+J)^{12}(1+|y|)^{-6}$. Writing the sine as a difference of exponentials gives two transforms at $A(l/N-g\pm y)$ with prefactor of order $A/N$. Use the derivative estimate between these arguments. Their distance $2Ay$ supplies the factor cancelling $1/y$, and $g-b>1/6$. Summing the bound for $l<0$ costs $O((1+J)^{12}A^{-4})$. The nonnegative part $W_+$ of the absolutely convergent Fourier series has real coefficients by symmetry. The integral in~\eqref{budget} equals $v^\top W_+(T)u$, since $F$ is analytic on a neighborhood of the closed disk. Apply~\eqref{embed}.

The left side of~\eqref{ideal} simplifies by symmetry to
\[
 \frac1\pi\int_{-A}^A \chi(x/A) S(x)\frac{1-\cos(gx)}x\dd x .
\]
On $1\le |x|\le A$ replace $S$ by its signed limit at bounded cost. Replacing $\chi$ by one costs $O(1)$ up to $A/(1+J)^2$ by its derivative bound and $O(1+\log(1+J))$ on the rest. The integral near zero and the cosine integral away from zero are bounded uniformly. The remaining integral is $\log A$.
\end{proof}

Take $J=\lceil 8\log_2 L\rceil+20$ and $A=L/(2J)$ for $L$ sufficiently large. Use $t=x/N$. By Lemma~\ref{local},
\begin{align}
 \frac{F(z)}N
 &=d\frac{1-e^{-\ii gx}}{\ii x}
   -e^{-\ii gx}\frac{Y(x)-d}{\ii x}
   +\frac{E(z)}N + O_\tau((1+|x|)/N).\label{separate}
\end{align}
The last term uses $1/(N(1-z))=1/(\ii x)+O(1/N)$. After integration the last two terms cost $O_\tau(A\eps+(A+A^2)/N)=O_\tau(1/J)$. Indeed $\eps$ is exponentially small in $N$ when $L$ is sufficiently large since $B_0\le N/L^2$.

In the second term the modulation cancels. Write $Z(x)=(Y(x)-d)/x$ with its removable value at zero. The maximum principle on the disk of radius $L$ gives $|Z|\le C_\tau$ there by the boundary estimate. Taylor truncation through degree $J$ on $[-A,A]$ costs $O_\tau(A2^{-J})$ in the integral. Even powers integrate to zero against the odd kernel $\chi S$. Every odd power through degree $J$ integrates to zero against $\chi(x/A)\sgn x$ by~\eqref{orth}. Against the difference of $S$ and its signed limit the constant still vanishes. The rest of the Taylor polynomial is $O_\tau(|x|/L)$ by Cauchy's coefficient estimates, costing $O_\tau(A/L)=O_\tau(1/J)$ after integration.

Combining~\eqref{budget}--\eqref{separate}, we get
\[
 d\big(\log L-O_\tau(1+\log J)\big)\le\pi+O_\tau(1/J).
\]
The last error must shrink because it is independent of $d$. The choice $A=L/(2J)$ ensures this without changing the leading logarithm. Since $\log L=O(J)$, for $d>0$ this proves
\begin{equation}\label{universal}
 d^{-1}\ge \frac{\lgp(N/B)}{2\pi}-O_\tau(\log(eh)).
\end{equation}
For bounded $L$ use $d\le1$. This proves the required upper estimate on hidden coefficients, including the upper estimate for arbitrary identical prefixes with $N=2D$ and $\eps=0$.

\subsection{Bounded remainder at high precision}

For $k=0$ a direct partial-sum estimate improves the remainder. Write $Q(z)=\sum q_jz^j$, $a_i=\lambda_i z$, $|z|=1$, and $s_r=\sum_{j\le r}q_jz^j$. Then
\[
 \sum_{r<N}s_r w^r
 =\frac{Q(zw)-w^NQ(z)}{1-w}
 =\sum_{i=1}^N w^{i-1}\prod_{j<i}(1-a_j)\prod_{j>i}(1-a_j w).
\]
Replace each factor $1-a_i w$ successively by $w(1-a_i)$ to telescope. Taking coefficient absolute sums and dividing by $|Q(z)|$ gives
\[
 \frac{\sum_{r<N}|s_r|}{|Q(z)|}
 \le\frac{1}{1-\tau}\sum_{j=0}^{N-1}\gamma^{-j}
 =\frac{\gamma^{-N}-1}{2\tau}.
\]
Consequently $F-d F_0=[QE]_{<N}/Q$ is bounded on the circle by $\eps(\gamma^{-N}-1)/(2\tau)$. When $\eps\le C\gamma^N$, its integral against $W$ for $J=0$, $A=\sqrt N$ costs $O_{\tau,C}(N^{-1/2})$. On this arc the Taylor bound of Lemma~\ref{local} gives
\[
 \frac{F_0(e^{-\ii x/N})}N
 =\frac{1-e^{-\ii gx}}{\ii x}+O_\tau((1+|x|)/N).
\]
The integrated approximation error for $dF_0$ is $O_\tau(d)$. Thus $d(\tfrac12\log N-O_\tau(1))\le\pi+O_{\tau,C}(N^{-1/2})$. This proves the bounded remainder in the same direction as~\eqref{universal}.

\section{Constructions attaining the precision law}\label{construct}

Take $N\ge2$, since a nilpotent shift handles bounded widths. Set $M=N-1$, $S=S_N$ and
\[
 T=(\tau I+S)(I+\tau S)^{-1},\qquad q=(1+\tau)^{-1}.
\]
The only eigenvalue of $T$ is $\tau$, and
\[
 (I+\tau S)^*(I-T^*T)(I+\tau S)=(1-\tau^2)(I-S^*S)\succeq0.
\]
We prescribe a real functional $\cL$ on the truncated shift algebra by its moments $x_j=\cL(S^j)$, $0\le j\le M$. A vector representation means $\cL(f(S))=v^\top f(S)u$, at cost $K=\|u\|\|v\|$. We first give a way to control this cost, then choose the moments.

\subsection{Norm cost of a smoothed sequence}

Suppose a real polynomial $A$ has $[z^{M-j}]A=x_j$ through $j=M$. Then the cost is at most
\begin{equation}\label{factor}
 \int_{-\pi}^{\pi}|A(e^{\ii t})|\dz.
\end{equation}
Indeed, assume $A\ne0$ and remove its open-disk zeros by a finite Blaschke product $B_*$ with real coefficients, grouping conjugates. Choose its sign so $A/B_*$ is positive at zero. This quotient has a real analytic square root $a$ in the disk. The factors $a,B_*a$ have squared coefficient norms equal to~\eqref{factor}, by Parseval on radii tending to one and continuity of their squared moduli. Boundary zeros are harmless. Truncate the two factors after degree $M$ and reverse the second coefficient vector. Their shift moments are precisely the specified convolution coefficients. This proves~\eqref{factor}.

Consider a probability mass function $(d_j)_{0\le j\le M}$ and its survival probabilities $x_j^\circ=\sum_{i\ge j}d_i$. Write
\[
 D_*(z)=\sum_{j=0}^M d_j z^{M-j},\qquad
 V(z)=z^{M+1}(1+z+\cdots+z^{M-1})/M .
\]
Then $A=(D_*-V)/(1-z)$ is a polynomial giving exactly these moments. If $\sum_jd_j^2\le C_\tau/H_*$, $1\le H_*\le M$, we claim
\begin{equation}\label{cost}
 K\le\pi^{-1}\log(M/H_*)+O_\tau(1)
       +\sum_{j=0}^M |x_j-x_j^\circ|
\end{equation}
for the target moments $x_j$. Correcting the coefficients of $A$ costs at most the last sum in circle norm. On $|t|\le 1/M$ the two numerator distributions have mass one and degrees at most $2M$, so cancellation makes the integral $O(1)$. Outside this interval $|V|\le2/(M|1-z|)$ contributes $O(1)$. For $1/M\le|t|\le1/H_*$ use $|D_*|\le1$ and $|1-e^{\ii t}|^{-1}=1/|t|+O(|t|)$. Both signs of $t$ together give $\pi^{-1}\log(M/H_*)+O(1)$. On the remaining arc use Cauchy--Schwarz and Parseval, giving $O((H_*\sum d_j^2)^{1/2})$.

For a related effect in Fourier analysis, Lorch and Newman~\cite[Theorem~1]{ln} analyze how binomial averaging changes the logarithmic term in two-sided Lebesgue constants. Here one needs a one-sided realization, the freedom to select the stable matrix and control of each observed coefficient.

As a baseline without widening ($W=0$), use $\Bin(M,q)$ as $d$. The largest atom is $O_\tau(M^{-1/2})$ by Stirling at a mode. Take $H_*=\sqrt M$ in~\eqref{cost}. Its reversed polynomial is $D_*(z)=((1+\tau z)/(1+\tau))^M$. If $\phi(z)=(\tau+z)/(1+\tau z)$, then $D_* f(\phi)$ is a polynomial of degree at most $M$ for every $f$ of degree at most $M$. Therefore
\begin{equation}\label{idealconstruct}
 \cL(f(T))=[z^M]\frac{D_*(z)}{1-z} f(\phi(z))=f(1).
\end{equation}
This gives exact hiding at cost $\log M/(2\pi)+O_\tau(1)$. It already proves the desired construction for $B\le h^5$, since then $\log B\le5\log h$. Together with the endpoint estimate this proves the bounded remainder.

\begin{lemma}[Widening the distribution]\label{mixture}
For $1\le W\le M$ there is a distribution $d$ with $\sum d_j^2=O_\tau((MW)^{-1/2})$ and a signed combination of $\Bin(M-i,q)$, $0\le i\le W$, with coefficients $a_i$ satisfying
\[
 \sum a_i=1,\quad \sum|a_i|\le\exp(C_\tau W\log(eM/W)),\quad
 \left\|d-\sum_i a_i\Bin(M-i,q)\right\|_1\le2^{-W}.
\]
\end{lemma}
\begin{proof}
Average $\Bin(M,q-s)$ for uniform $s\in[0,r]$, where $r=c_0\sqrt{W/M}$ and $c_0>0$ is small depending on $\tau$. Integrating each mass over the whole unit parameter interval gives $1/(M+1)$ by the beta integral. Hence $\max d_j\le1/((M+1)r)$, proving the sum of squares bound.

Let $P=1-q+qz$. Before averaging truncate $(P+s(1-z))^M$ at order $W$ in $s$. Using $1-z=(1-P)/q$ gives a signed combination of $P^{M-i}$ with coefficient absolute sum at most $\sum_{j\le W}\binom Mj(2r/q)^j$. This has the claimed bound and the total mass is one by setting $z=1$.

A coefficient bound by absolute values would be expensive for the discarded terms. Instead take independent Bernoulli variables $X_i$ of parameter $q$. The likelihood ratio for parameter $q-s$ is $\prod_i(1+s\xi_i)$ with centered $\xi_i=(q-X_i)/(q(1-q))$. Products on distinct subsets are orthogonal. The degree-$j$ part has $L^2$ norm
\[
 \sqrt{\binom Mj}\left(\frac{s}{\sqrt{q(1-q)}}\right)^j
 \le \left(\frac{e c_0^2 W}{j q(1-q)}\right)^{j/2}
 \le 2^{-j}\quad(j>W)
\]
for small enough $c_0$. Grouping by total count gives the generating function above, degree by degree. This grouping and averaging over $s$ cannot increase the $L^1$ bound on the remainder. Summing the geometric tail proves the lemma.
\end{proof}

\subsection{When spare dimensions dominate}

Suppose $B>h^5$ and $k\ge B_0$. Apply Lemma~\ref{mixture} with $W=k$. Use the survival probabilities of the signed combination for $x_j$. Its reversed polynomial is
\[
 \sum_{i=0}^k a_i z^i\left(\frac{1+\tau z}{1+\tau}\right)^{M-i}.
\]
This polynomial has value one at one and is divisible by $(1+\tau z)^m$ since $M-k=m$. Thus~\eqref{idealconstruct} holds exactly through degree $m$ with this signed reversed polynomial in place of $D_*$. Each survival differs from the target by at most $2^{-k}$. Here $k/\log N\to\infty$ uniformly as $N\to\infty$ on this branch. If $B\le\sqrt N$ use $k\ge B/2>h^5/2$ and $h\ge\tfrac12\log N$, and otherwise use $k\ge\sqrt N/2$. Taking $H_*=\sqrt{Mk}$ in~\eqref{cost} gives
\[
 K\le \frac1{2\pi}\log(M/k)+O_\tau(1)
   \le\frac1{2\pi}\lgp(N/B)+O_\tau(1).
\]

\subsection{When the allowed error dominates}

Now $B>h^5$ and $k<B_0$. We impose the stronger requirement of small summed absolute error for \emph{all} $N$ lags. A direct change to the moment distribution could be visible at these lags. We will change it through a projection chosen to exploit cancellation in the observed basis.

Choose
\begin{equation}\label{params}
 W=\lfloor c B_0/h^2\rfloor,\qquad \ell=\log(eM/W),\qquad
 R=\lceil C_0 W\ell\rceil .
\end{equation}
We take $C_0$ sufficiently large depending on $\tau$, then $c>0$ sufficiently small. For large $N$, $W/\log N\to\infty$ uniformly, by splitting at $B=\sqrt N$ as before. Also $W<R<M/2$, and $R\log(eM/R)$ can be made smaller than any fixed positive multiple of $B_0$. Indeed $B_0\le1+N\log(1/\gamma)$, $\ell\le C(1+\log(1/c))h$ and hence
\[
 R\log(eM/R)\le 2C_0 W\ell^2
 \le C' C_0 c(1+\log(1/c))^2 B_0 .
\]

Let $a_i$ and $d$ be as in Lemma~\ref{mixture}. Change basis to
\[
 Y=\frac{T-\tau I}{1-\tau}=(1+\tau)S(I+\tau S)^{-1},
 \qquad S=Y((1+\tau)I-\tau Y)^{-1}.
\]
The powers $Y^l$, $0\le l\le M$, are a basis since the coefficient on $S$ in $Y$ is nonzero. Given a real sequence $(u_j)_{j\ge0}$, prescribe
$\cL(Y^l)=1+u_{M-l}$. The inverse transform gives $x_0=1+u_M$ and, for $1\le j\le M$,
\begin{equation}\label{inverse}
 x_j=\cL(S^j)=\sum_{l=j}^M\binom{l-1}{j-1}
           \frac{\tau^{l-j}}{(1+\tau)^l}(1+u_{M-l}).
\end{equation}
These nonnegative weights are the probabilities of the $j$th Bernoulli success of parameter $q$ occurring on trial $l$, so their sum is at most one. Start with $u_s^0=-\sum_{i>s}a_i$, zero for $s\ge W$. Then $1+u^0_{M-l}=\sum_{i\le M-l}a_i$ and
\[
 x_j^0=\sum_{i=0}^W a_i\PP\{\Bin(M-i,q)\ge j\},\quad 0\le j\le M .
\]
This is within $2^{-W}$ of the prescribed survival probabilities.

\paragraph{Projection.}
To see which projection to use, try a correction $u_s=(-\gamma)^s$. Expanding $T^t=(\tau I+(1-\tau)Y)^t$ for $t\le M$ gives
\[
 \cL(T^t)-1=(-\gamma)^M\big(\tau-(1-\tau)/\gamma\big)^t=(-\gamma)^M(-1)^t .
\]
The alternating signs keep the error small at every observed lag. We therefore choose a Blaschke factor with a zero at $-\gamma$ and repeat it $R$ times to allow polynomial multiples of this alternating sequence.

Let $\Hh$ be the space of analytic series with square-summable coefficients, with coefficient norm $\|\cdot\|_2$. Write
\[
 U_0(z)=\sum_{s<W}u_s^0 z^s,\qquad
 B_*(z)=\left(\frac{z+\gamma}{1+\gamma z}\right)^R .
\]
Project $U_0$ orthogonally to $\Hh\ominus B_*\Hh$, obtaining $U=\sum_su_s z^s$. Multiplication by $B_*$ is isometric on the circle. Thus $U=U_0-B_*P_+(\overline B_*U_0)$ where $P_+$ keeps the nonnegative Fourier modes. Coefficients are real. Cauchy's estimate at radius $1/2$ yields
\[
 |[z^j]B_*|\le2^j\left(\frac{\gamma+1/2}{1+\gamma/2}\right)^R.
\]
Only $j<W$ enter the projection error. Therefore
\[
 \|U-U_0\|_2\le W^{3/2}\|a\|_1\,2^W
 \left(\frac{\gamma+1/2}{1+\gamma/2}\right)^R
 \le e^{-c_\tau W\ell}
\]
for large enough $C_0$. By~\eqref{inverse} the same bound applies to each $|x_j-x_j^0|$. Thus~\eqref{cost} with $H_*=\sqrt{MW}$ gives
\begin{equation}\label{projcost}
 K\le\frac{\log(M/W)}{2\pi}+O_\tau(1)
 \le \frac{\lgp(N/B)}{2\pi}+O_\tau(\log(eh)).
\end{equation}

\paragraph{Why the projection hides the change.}
Orthogonality to $z^s(z+\gamma)^R\in B_*\Hh$ means $(\mathsf E+\gamma)^R u=0$ with $\mathsf E$ the forward translation of the sequence. Dividing out $(-\gamma)^s$ turns this into a vanishing $R$th difference, so
\[
 u_s=(-\gamma)^s\sum_{j<R}A_j\binom{s}{j},\qquad
 |A_j|\le\|U_0\|_2(1+1/\gamma)^j .
\]
The estimate follows by taking forward differences at zero and using $\|U\|_2\le\|U_0\|_2$. For $t\le M$,
\[
 \cL(T^t)-1=\sum_{l=0}^t\binom tl\tau^{t-l}(1-\tau)^l u_{M-l}.
\]
After extracting $(-\gamma)^M$, the coefficient of $A_j$ is
\begin{align*}
 \sum_{l=0}^t\binom tl\tau^{t-l}[-(1+\tau)]^l\binom{M-l}j
 &=[z^j](1+z)^{M-t}(-1+\tau z)^t .
\end{align*}
Its absolute value is at most $\binom Mj$. The cancellation is essential. Bounding each summand first would lose an exponential factor. We conclude that
\[
 \sum_{t=0}^M|\cL(T^t)-1|
 \le N\gamma^M\sqrt W\|a\|_1\sum_{j<R}\binom Mj(1+1/\gamma)^j
 \le\gamma^M e^{B_0/2}\le\eps .
\]
Indeed the logarithm of the factor after $\gamma^M$ is at most $C_\tau R\log(eM/R)$, using $W/\log N\to\infty$. Choose $c$ in~\eqref{params} accordingly. The last inequality uses $\eps=\gamma^N e^{B_0-1}$ on this branch and $B_0\to\infty$.

In all cases $x_0$ equals one or tends uniformly to one. Realize the moments by~\eqref{factor}, then normalize as in~\eqref{normal}. This only decreases the training error. The bound~\eqref{projcost} and the exact constructions give the other direction of~\eqref{universal}. The two-sided order follows by using $p\le1$ for bounded $h$. Finally $\|T^j\|\le 2^N((\tau+1/2)/(1+\tau/2))^j$ by Cauchy's estimate on the first $N$ coefficients of $\phi^j$ at radius $1/2$. Since $pK\le1$ this gives the promised late response. This completes Theorems~\ref{precision} and~\ref{more}.

\section{What precision costs in observations}

\begin{proof}[Proof of Corollary~\ref{test}]
The tester knows $D,\tau,s$. The model is fixed through all trials and its vectors and internal states are hidden. Each elapsed step counts, and the bound is on the worst-case budget. The null is realizable by taking $T=0$ and distinct coordinate input and readout, one on the unit mode and one in the stable block.

Put $d_r(s)=\min_{|p|\ge s}\|(h_0,\ldots,h_{D-1})\|_r$, $r=1,\infty$. Compactness gives
\[
 d_\infty\le d_1\le Dd_\infty,\qquad
 d_\infty(s)\le\eps\ \Longleftrightarrow\
 \Pp_D(\eps)\ge s .
\]
If $d_\infty=0$ all allowed experiments coincide for some alternative and the null. Otherwise
\begin{equation}\label{testbasic}
 \frac{2\log 2}{3d_1^2}\le N_D(s)\le
 D\left\lceil\frac{8\log(6D)}{d_\infty^2}\right\rceil .
\end{equation}
For the lower bound choose a minimizer of $d_1$. Conditional on the tester's random seed and any past observations the next control and reset decision are fixed. The alternative's mean is a convolution with those realized controls since the last reset. Its magnitude is at most $d_1$ at every such history. By the Gaussian divergence formula and the chain rule, the relative entropy from null to alternative on the transcript of $N$ steps is at most $Nd_1^2/2$. Early stopping can be padded. Data processing for the decision gives at least the Bernoulli divergence from $1/3$ to $2/3$, which equals $(\log 2)/3$. For the other direction repeat reset trials of length $D$ with a unit impulse. Reject if any absolute lagwise sample mean exceeds $d_\infty/2$. Gaussian tails and a union bound give~\eqref{testbasic}. In particular
\[
 \log N_D(s)=-2\log d_\infty(s)+O(\log(eD)).
\]

For $s=c/\log D$ the exact-zero estimate gives impossibility if $c<2\pi$. If $c>2\pi$, put $\alpha=1-2\pi/c$. For any fixed $0<\delta<\min(\alpha,1-\alpha)$, apply Theorem~\ref{precision} at
$\eps_\pm=\gamma^D\exp(D^{\alpha\pm\delta})$.
For all large $D$ the maxima straddle $s$, so $\eps_-<d_\infty(s)\le\eps_+$. Taking logarithms and then $\delta\downarrow0$ gives the first claim.

For small fixed $s$, take $\eps=\gamma^D\exp(\delta D)$ with
\[
 \delta_\pm=\exp(-2\pi/s\pm C\log(1/s)).
\]
For each $\delta=\delta_\pm$, the reciprocal maximum is $\log(1/\delta)/(2\pi)+O_\tau(\log(1/s))$ for large $D$, by the uniform estimate. Taking $C$ sufficiently large again brackets $d_\infty(s)$. Substitute in~\eqref{testbasic} and divide by $D$ to obtain the second claim.
\end{proof}

\subsection{A different transition at half strength}

The previous regimes require long experiments in aggregate. Near $s=1/2$ we can determine the number of steps up to constants using a single trial. The threshold comes from $|b_0c_0|+\|b_{\rm st}\|\|c_{\rm st}\|\le1$. At $s=1/2$ these two terms can cancel at lag zero but keeping the cancellation for many lags requires near equality throughout a contraction orbit.

\begin{theorem}\label{half}
For some $\delta_\tau>0$ and all sufficiently large $D$,
\[
 N_D(s)\asymp_\tau
 \begin{cases}
 \min\{(2s-1)^{-2/3},D^{4/7}\},&1/2\le s\le1,\\
 \max\{D\sqrt{1-2s},D^{4/7}\},&1/2-\delta_\tau\le s\le1/2 .
 \end{cases}
\]
A negative power of zero denotes infinity. A single constant input from reset attains the upper bounds.
\end{theorem}

\begin{proof}
For $1\le n\le D$, $m=n-1$, set $h_j'=(\sgn p)h_j$. We first show that for $|p|\ge s$,
\begin{equation}\label{modulus}
 \frac1n\sum_{j<n}h'_j\ge 2s-1+c_\tau(1-s)(m/D)^2 .
\end{equation}
Write $h'_j=|p|-\kappa x_j$ with $0\le \kappa\le1-|p|$, $x_j=v^\top T^ju$ for unit vectors. Then $h'_j\ge s-(1-s)(x_j)_+\ge2s-1+(1-s)(1-x_j)/2$. For $n\ge2$ take $l=\lfloor n/2\rfloor$, $S=\sum_{j<2l}(1-x_j)$ and
\[
 y=(I+T+\cdots+T^{l-1})^2u .
\]
The coefficients sum to $l^2$ and each is at most $l$, so $\|y\|\ge v^\top y\ge l^2-lS$. On applying $I-T$ we obtain a difference of two consecutive sums of $l$ vectors. Subtract $v$ from every vector. Since $\|T^ju-v\|^2\le2(1-x_j)$, Cauchy--Schwarz gives $\|(I-T)y\|\le2\sqrt{lS}$. The resolvent bound in the proof of Lemma~\ref{local}, valid independently of $L$, yields $l^2\le lS+2C_\tau D\sqrt{lS}$ for $C_\tau=2/(1-\tau)$. As $S\le4l$ and $l\ge n/3$, this proves~\eqref{modulus}. The case $n=1$ is immediate.

Conversely there is one system with all its first $n$ coefficients equal, of magnitude at most
\begin{equation}\label{flat}
 [2s-1+4(1-s)(m/D)^2]_+ .
\end{equation}
For $m=0$ choose $p=\max(s,1/2)$ with opposite stable signs. When $m>0$ put $L=\lfloor D/m\rfloor$. If $L=1$, a constant response $s$ from input entirely on the pole suffices. For $L\ge2$ use the elementary sine construction related to the Jordan calculation of Tich\'y and Liesen~\cite{tl}. Put
\[
 z_i=\sqrt{2/L}\sin((i+1)\pi/L)\quad(0\le i<L),\qquad
 w=(z+S_L z)/\|z+S_L z\|.
\]
Both $z$ and $S_L z$ have norm one, and the sine recurrence gives their inner product $\cos(\pi/L)$. Both correlations with $w$ therefore equal $\rho=\cos(\pi/(2L))$. Repeat each entry of $z,w$ in a block of $m$ copies divided by $\sqrt m$ and pad with zeros to dimension $D$. Each correlation after $j\le m$ shifts is the convex combination of the two equal endpoints with weights $1-j/m,j/m$. Since $D/m<L+1\le3L/2$, $1-\rho\le4(m/D)^2$. Choose $p=\max(s,\rho/(1+\rho))$ with pole entries $\sqrt p$ and opposite stable signs at amplitudes $\sqrt{1-p}$. This gives~\eqref{flat}.

For a budget $N\le D$, use~\eqref{flat} with $n=N$. At each step even an adaptive control produces a conditional mean of magnitude at most $N$ times that bound. The divergence argument of~\eqref{testbasic} requires
\[
 N^{3/2}[2s-1+4(1-s)(N/D)^2]_+\ge c .
\]
For the other direction take $4\le N\le D$ unit inputs without a reset and sum the outputs on the last half of the trial. Counting observations from one, at elapsed time $t\ge N/2$ the sign-adjusted mean of $y_{t-1}$ is at least $t[2s-1+(c_\tau/16)(1-s)(N/D)^2]$ by~\eqref{modulus}. Reject when the absolute sum exceeds twice its null standard deviation. Gaussian tails give both errors below $1/3$ if
\[
 N^{3/2}[2s-1+(c_\tau/16)(1-s)(N/D)^2]_+\ge C .
\]
For $s\ge3/4$ a constant number suffices. From $1/2$ to $3/4$ either $N^{3/2}(2s-1)$ or $N^{7/2}/D^2$ can reach constant order. Below $1/2$ one must both overcome the offset $1-2s$ and reach the latter scale. These inequalities give the displayed orders by taking a sufficiently small lower multiple and a sufficiently large upper multiple. Choose $\delta_\tau$ small enough after the upper multiple so that this budget fits a single trial. A larger budget than $D$ already satisfies the claimed lower bound.
\end{proof}

\section{Two different models with the same data}\label{twomodels}

The recurrence with characteristic polynomial
$(x-1)\det(xI-T_1)\det(xI-T_2)$ annihilates the difference of the impulse sequences. This gives zero error in~\eqref{prate} for $m\ge2D$. For $m<2D$ apply~\eqref{universal} to the direct sum in Section~\ref{analysis} with $N=2D$, $n=m+1$, $B=2D-m$. The hard part of the other direction is splitting cancellation across two stable blocks with separate norm constraints.

\subsection{Why only one system pays the leading cost}\label{phase}

Applying the single-system bound to a difference loses a factor of two in the leading constant. We recover it by testing the spectra separately. Suppose $m<2D$, $N=2D$, $n=m+1$, $k=N-n$, $H=N/(k+1)$ and $h=1+\log H$. After ordering the systems, the difference of the stable generating functions divided by two,
\[
 F=(F_1-F_2)/2,\qquad F_i(z)=v_i^\top(I-zT_i)^{-1}u_i,
\]
has its first $n$ coefficients equal to $d=(p_2-p_1)/2\ge0$, with $\|u_i\|\|v_i\|\le1$. For $d>0$ we prove
\begin{equation}\label{halfcost}
 d^{-1}\ge\frac1\pi\log H-O_\tau(\log(eh)).
\end{equation}
Take $H$ sufficiently large. For each block form the Blaschke product and its boundary phase derivative at one
\[
 B_i(w)=\prod_{\lambda\in\sigma(T_i)}\frac{w-\lambda}{1-\bar\lambda w},
 \qquad d_i=\sum_{\lambda\in\sigma(T_i)}
 \frac{1-|\lambda|^2}{|1-\lambda|^2}
\]
with multiplicities. The factors pair under conjugation, so $B_i(1)=1$. From $2\Rea(\lambda/(1-\lambda))=(1-|\lambda|^2)/|1-\lambda|^2-1$ and Lemma~\ref{local},
\[
 gN=D-k+(d_1+d_2)/2,\qquad gN-\min(d_1,d_2)\ge D-k\ge N/4 .
\]
We want the analytic part of the test to be close to an analytic multiple of $B_i$. Every such multiple vanishes at $T_i$ by Cayley--Hamilton. Dividing the boundary test by $B_i$ reduces its modulation by $d_i$ to first order. For the smaller $d_i$ the remaining frequency is still large enough that discarding negative frequencies costs very little.

Take the block $i$ with smaller $d_i$. Use $W$ from Lemma~\ref{witness} with $L=\sqrt H$, $J=\lceil8\log_2 L\rceil+20$, $A=L/(2J)$. On the support of $W$ divide by $B_i(e^{\ii t})$. This changes the modulation $gN$ to $gN-d_i$ and multiplies the cutoff in variable $s=Nt/A$ by
\[
 U(s)=\frac{\exp(\ii d_i As/N)}{B_i(\exp(\ii As/N))}.
\]
The logarithm vanishing at zero is analytic on $|s|\le2$ for large $H$. Its linear term vanishes by the definition of $d_i$ and its modulus is $O_\tau(DA^2/N^2)$ there, by Taylor expansion of each separated factor. In particular $U$ has bounded derivatives through order six on $[-1,1]$ by Cauchy's estimates.

Write subscripts $+,-$ for the nonnegative and negative Fourier parts. The integrations by parts in Lemma~\ref{witness} apply to $W/B_i$ with frequency margin $1/4-1/8$ and cutoff $\chi U$. Thus on the circle
\[
 \|W_-\|_\infty+\|(W/B_i)_-\|_\infty
 \le C_\tau(1+J)^{12} A^{-4}.
\]
The analytic function $W_+-B_i(W/B_i)_+$ equals $B_i(W/B_i)_--W_-$ on the boundary. Since $B_i(T_i)=0$ by Cayley--Hamilton, the contraction bound following~\eqref{embed} gives $\|W_+(T_i)\|\le C_\tau(1+J)^{12}A^{-4}$. On the other block we still have the original bound $\pi+O((1+J)^{12}A^{-4})$. Hence the integral in~\eqref{budget} for the half difference costs only $\pi/2+O_\tau((1+J)^{12}A^{-4})$. The remainder estimates after~\eqref{separate} are unchanged. We obtain
\[
 d(\log L-O_\tau(1+\log J))\le\pi/2+O_\tau(1/J),
\]
which proves~\eqref{halfcost}. Bounded $H$ follows by enlarging the constant.

\subsection{Realization from a contour}\label{realize}

Suppose a real rational function $A_\lambda(w)$ vanishes at infinity and its only pole is at $\lambda\in(-1,1)$, of order at most $D$. Its coefficients of $w^{-j-1}$ are $\cL(w^j)$ with $\cL(f)$ the residue of $fA_\lambda$ at $\lambda$. If this functional on polynomials is represented by a complex measure of total variation at most $M_0$ on the closed disk, its moments can be realized on
\[
 T_\lambda=(\lambda I+S_D)(I+\lambda S_D)^{-1}
\]
with real vectors of norm product at most $M_0$.

Indeed, write $\psi(w)=(w-\lambda)/(1-\lambda w)$. The integral identity extends to functions analytic near the disk by Taylor approximation, including convergence of derivatives at the pole. Thus $x_j=\cL(\psi^j)$ is real and vanishes for $j\ge D$. Push the measure through $\psi$ and replace interior masses by their Poisson measures on the circle, preserving analytic moments without increasing total variation. Average with the complex conjugate of the reflected measure to obtain $\mu$ with real moments in both directions. For integers $l>D$ put
\[
 F_l(z)=\frac{1}{l}|1+z+\cdots+z^{l-1}|^2,\qquad
 A_l(z)=z^{D-1}\int F_l(z/\zeta)\dd\mu(\zeta)
\]
on the unit circle. The Fourier coefficients of $F_l$ are $(1-|j|/l)_+$. Negative powers of $A_l$ vanish by the zero moments. Thus $A_l$ is a real polynomial with coefficients $[z^{D-1-j}]A_l=(1-j/l)x_j$ for $0\le j<D$ and normalized circle $L^1$ norm at most $M_0$. Apply~\eqref{factor} and balance the two vector norms. By compactness in fixed dimension a subsequence of these pairs converges as $l\to\infty$, yielding the exact moments at cost at most $M_0$. Taylor expansion of $f\circ\psi^{-1}$ through degree $D-1$ realizes $\cL(f)$ on $T_\lambda$ since $\psi(T_\lambda)=S_D$ and the remainder in $w$ vanishes to order $D$ at $\lambda$. Exact pole order $D$ forces $x_{D-1}\ne0$.

A nonzero stable response of norm product $K_0$ can be combined with a signed persistent coefficient $p$ if $|p|+K_0\le1$. Choose squared pole coordinates $X,Z$ with $XZ=p^2$, $(1-X)(1-Z)=K_0^2$. As $X$ runs from $|p|$ to one and $Z=p^2/X$, the second product runs continuously from $(1-|p|)^2$ to zero. At $p=0$ take $Z=0$. Rescale the stable vectors reciprocally and assign signs. For direct sums of stable responses one may add costs by balancing each pair before concatenation.

\subsection{An elementary construction with an exact lag formula}

We first match the order in~\eqref{prate} for $\tau\ge1/\sqrt2$ with two repeated real poles. This proof also describes the entire gap trajectory. Appendix~\ref{normalappendix} obtains the sharp constant in~\eqref{sharpair} down to $\tau_*$ by distributing the second spectrum on an arc.

Set $\tau\ge1/\sqrt2$, $k=2D-m-1$, $l=\lfloor k/2\rfloor$ and $b=k-l+1$. Consider
\begin{equation}\label{split}
 G(w)=\left(\frac{1-\tau^2}{w^2-\tau^2}\right)^D,\quad
 V(w)=\left(\frac{1+w}{2}\right)^l
       \frac{1+w+\cdots+w^{b-1}}{b},\quad
 A(w)=\frac{1-G(w)V(w)}{w-1}.
\end{equation}
The value at one is removable. The only poles are $\pm\tau$, both of order $D$ since $V(\pm\tau)\ne0$. Because $GV=O(w^{-m-1})$ at infinity, the coefficients of $w^{-1},\ldots,w^{-m-1}$ in $A$ are all one. Split $A=A_++A_-$ into principal parts at the two poles. Denote their respective moments by $s_{+,j}$ and $s_{-,j}$.

Each residue functional is represented on the positively oriented boundary of its half disk by $A(w)\dd w/(2\pi\ii)$. We may subtract $1/(w-1-1/D)$ from $A$ inside these integrals since this function is analytic across both half disks. This removes a logarithmic expense away from one. On the shared diameter $w=\ii y$,
\[
 |G(\ii y)|=\left(\frac{1-\tau^2}{\tau^2+y^2}\right)^D\le1,\qquad |V(\ii y)|\le1 .
\]
The diameter thus costs $O(1)$. On $w=e^{\ii t}$, $|G|\le1$ and $|V|\le\min(1,C/(b|t|))$. For $|t|\le1/D$, $|(GV)'|\le C_\tau D$ on the circle by differentiation, so the integrand is $O_\tau(D)$. For $1/D\le |t|\le\pi$, the difference between the two simple fractions is $O(1/(Dt^2))$, while $GV/(w-1)$ costs at most $C\min(1,1/(b|t|))/|t|$. Each total variation is at most
\[
 C_\tau(1+\lgp(D/b))\le C'_\tau(1+\log(2D/(2D-m))).
\]
Choose $c$ a small positive constant depending on $\tau$ divided by $1+\log(2D/(2D-m))$. Take full responses
\[
 h_j^{(1)}=c/2-c s_{+,j},\qquad h_j^{(2)}=-c/2+c s_{-,j}.
\]
Both systems have unit vectors by the preceding realization and norm budget, agree through $m$ and have limiting gap $c$. This proves~\eqref{prate}.

\paragraph{When disagreement appears.}
In fact the gap of this construction has a closed form at every lag. In~\eqref{split} let $B_1$ have law $\Bin(l,1/2)$, let $U$ be uniform on $\{0,\ldots,b-1\}$ and let $Z$ be the sum of $D$ independent geometric variables with probabilities $(1-\tau^2)\tau^{2i}$ at $i\ge0$, with all draws independent. Then
\begin{equation}\label{lag}
 h_j^{(1)}-h_j^{(2)}=c\,\PP\{m+1+B_1+U+2Z\le j\}.
\end{equation}
Indeed $V$ is palindromic of degree $k$, so the generating function of the gap divided by $c$ equals
\[
 \frac{1}{1-z}-\frac{A(1/z)}z
 =\frac{z^{m+1}V(z)}{1-z}\left(\frac{1-\tau^2}{1-\tau^2z^2}\right)^D .
\]
The factor $(1-z)^{-1}$ forms the cumulative probabilities. Thus the gap first becomes positive at $m+1$, where it equals $c(1-\tau^2)^D/(2^l b)$, and increases weakly to $c$. Since $m+1+B_1+U\le2D$ and $\E Z=D\tau^2/(1-\tau^2)$, it is at least $c(1-e^{-c_{\tau,\eta}D})$ at every $j\ge(2/(1-\tau^2)+\eta)D$ for any fixed $\eta>0$. This follows from the exponential moment bound for sums of independent variables, since a geometric variable has a finite moment generating function near zero.

\paragraph{Minimal pairs with positive persistent coefficients.}
Fix $\alpha>1/2$ as in the theorem. Reserve one stable state per system and apply~\eqref{split} with $D-1$ replacing $D=\lceil\alpha m\rceil$. Then $l$ grows linearly with $m$ and the two costs are bounded. On the left half disk $|(1+w)/2|\le 1/\sqrt2$. Represent the negative-pole functional by integrating just $-GV/(w-1)$, since $1/(w-1)$ is analytic there. Its cost is $O(2^{-l/2})$. In particular every $s_{-,j}$ is exponentially small.

Choose a fixed small $c>0$. Take $p_2\in[e^{-m},2e^{-m}]$ avoiding the single value $-c s_{-,0}$, and $p_1=p_2+c$. Use the same signed stable terms $-cs_{+,j},cs_{-,j}$ as above. The initial common response is now $a=p_2+cs_{-,0}\ne0$. Use the reserved state in each system as a scalar zero transition with response $-a$ at lag zero. Its cost $|a|$ is exponentially small. This makes $h_0=0$ and maintains the norm budgets. Equation~\eqref{lag} continues to hold with the reduced pole order since the two added corrections are identical. All common coefficients through $m$ are exponentially small. The stable powers of the two M\"obius shifts decay exponentially beyond $C_\tau D$ by the same coefficient estimate as in Section~\ref{construct}, using $|\lambda|=\tau$ for either sign.

Both systems are minimal for the entire response. Their rational functions
\[
 \frac{p_1}{w-1}-cA_+(w)-\frac{a}{w},\qquad
 \frac{p_2}{w-1}+cA_-(w)-\frac{a}{w}
\]
have poles of orders $D-1$, one and one respectively at $\pm\tau$ (one sign per system), zero and one, with no cancellations. A lower-dimensional realization would have a denominator of smaller degree. The two pairs of unit vectors have identical Gram matrices, determined by the common $h_0$. An orthogonal change of coordinates therefore aligns the pairs, without requiring the unit eigenspaces to be known or aligned.

\subsection{Every positive cap permits some training length above the width}\label{tinycap}

We give an elementary construction in which the second block is nilpotent. Fix $0<\tau<1$, take $a=1-\tau$, $D=\lceil\alpha m\rceil$ with $\alpha<1$ sufficiently close to one, and write $s=m-D$, $L=\lfloor\tau m/4\rfloor$. Assume $s\le\tau m/4$ and $m$ is large. Start with $T=\tau I+aS_D$, a unit $u$ flat on its first $L$ slots and zero elsewhere, and $v$ equal to $1/\sqrt L$ everywhere. The overlaps $r_i=v^\top S_D^i u$ equal one through $D-L$ then decrease linearly to zero at $D$. For
\[
 P_{ji}=\binom ji a^i\tau^{j-i},\qquad F_j^0=v^\top T^j u=\sum_i P_{ji} r_i,
\]
we have $0\le1-F_j^0\le e^{-\tau m/8}=:\delta$ through $m$. Indeed $D-L\ge (1-\tau/2)m$ and the exceptional event requires fewer than $\tau m/2$ unshifted steps among $m$ trials. Apply the binomial Chernoff bound and monotonicity in the number of trials.

We make $F_D,\ldots,F_m$ exactly equal to $1-\delta$ while keeping $F_0=1$ and changing all earlier entries exponentially little. Set $i_*=\lfloor(D+1)a\rfloor$, a mode at time $D$. Then $P_{j,i_*}\ge\tau^s/(D+1)$ for $D\le j\le m$ by extending with no shifts. Interpolate
\[
 Y(j-D)=\frac{1-\delta-F_j^0}{P_{j,i_*}}\quad(D\le j\le m),\qquad
 Y(j-D)=\sum_{t=0}^s c_t\binom{j-i_*}{t}
\]
by a polynomial of degree at most $s$. Change the overlaps by
\[
 \Delta r_{i_*+t}=c_t\binom{i_*+t}{t}(\tau/a)^t .
\]
The change in $F_j$ on the prescribed tail is $P_{j,i_*}Y(j-D)$ by the ratio of binomial probabilities.

For clarity, the Newton coefficients in the basis $\binom{j-D}{u}$ have magnitude at most $2^s(D+1)\delta\tau^{-s}$ by forward differences. Translating to the displayed basis uses the coefficients $\binom{i_*-D}{u-t}$, of magnitude at most $\binom ms$ since $D-i_*+u-t-1\le m$ and $s\le m/2$. The same bound holds for $\binom{i_*+t}{t}$. Thus
\[
 \max_i|\Delta r_i|\le (m+1)^2\delta
  \left(\frac{2}{\tau}\max(1,\tau/a)\right)^s\binom{m}{s}^{\!2} .
\]
Since $\binom ms\le(em/s)^s$ for $s>0$, the limsup as $m\to\infty$ of the log of the factor multiplying $\delta$, divided by $m$, tends to zero as $\alpha\uparrow1$. Choose $\alpha$ fixed to make the whole bound exponentially small and $1\le i_*$, $i_*+s+1<D-1$. If $F_{D-1}$ equals the target, add $\lambda\prod_{j'=D}^m(j-j')$ with $\lambda\ne0$ sufficiently small, possibly depending on $m$. Extend the same coefficient conversion to $t=s+1$. The predecessor changes by $P_{D-1,i_*}\lambda(-1)^{s+1}(s+1)!\ne0$ while the prescribed tail and the last overlap are unchanged. The correction map is linear on a finite-dimensional space, so the added maximum change can be made below $e^{-m}$. All changes to earlier $F_j$ are bounded by the maximum change in $r_i$.

Realize the new overlaps by keeping $u$ and changing $v$ backwards via
\[
 \Delta v_i=\sqrt L(\Delta r_i-\Delta r_{i+1})+\Delta v_{i+L},
\]
where out-of-range entries vanish. This inverts the moving sums and gives
\[
 \|\Delta v\|\le 2D^{3/2}\sqrt L\max_i|\Delta r_i|,\qquad K=\sqrt{D/L}+o(1).
\]
Use~\eqref{normal} with $p_1=1/(1+K)$, giving $h_j=p_1(1-F_j)$. Set $p_2=p_1\delta>0$. For the second model use $S_D$ with stable input $e_0$ and readout $(h_i-p_2)_{0\le i<D}$ before rescaling. Its exponentially small norm fits the budget and the tail equals $p_2$ exactly. At $j\ge2m/a$ the first stable power is bounded by $\PP\{\Bin(j,a)<D\}$, exponentially small. Both stable blocks use their full Jordan chains since their first input and last readout entries are nonzero. The simple unit poles are active, so the systems are minimal. The same Gram argument aligns the inputs and readouts. This proves the assertion for some ratio above one at any fixed positive cap. The remaining claims of Theorem~\ref{pairs} follow from~\eqref{halfcost} and Theorem~\ref{normalcap}.

\subsection{Why the cap matters}

A second boundary follows from standard spectral convergence estimates for contractions~\cite{srw}. We include a proof to handle the boundary itself. Set $\nu=(1+\tau)/(1-\tau)$. For any fixed $\delta>0$ the radius $R_{m,D}$ is exponentially small if $m\ge(\nu+\delta)D$. Moreover, as $D\to\infty$,
\[
 m/D\longrightarrow\nu\quad\Longrightarrow\quad R_{m,D}\longrightarrow0 .
\]
In particular at $\tau<1/3$ this obstruction occurs before the doubled-width threshold.

For a stable block put $B_*(z)=\prod_\lambda(z-\lambda)/(1-\bar\lambda z)$. By Cayley--Hamilton $B_*(T)=0$. At $|z|=t\in(\tau,1)$ the function of $w$ given by $(B_*(z)-B_*(w))/(z-w)$ has a removable singularity and supremum norm at most $2/(1-t)$ on the disk. Apply~\eqref{embed} and use $|B_*(z)|\ge((t-\tau)/(1-t\tau))^D$, minimizing each factor at the same phase and maximal allowed radius. Cauchy integration of the resulting resolvent bound gives
\[
 \|T^j\|\le\frac{2t^{j+1}}{1-t}\left(\frac{1-t\tau}{t-\tau}\right)^D.
\]
For $t=e^{-u}$ the log of the parenthesis is $\nu u+O_\tau(u^3)$ by oddness. A small fixed $u$ gives the first assertion by testing at lag $m$. Taking $u=D^{-1/3}$ gives $O_\tau(D^{-3})$ for $j\ge J=\lceil\nu D+5D^{1/3}\log D\rceil$.

When $m/D\to\nu$, set $b=\max(1,J-m)=o(D)$. The polynomial
\[
 f(z)=\sum_{l=b}^m (z^{m-l}-z^{m+l})/l
\]
is uniformly bounded on the disk by the bounded sine sums on the circle. Indeed at phase $t$ split at $1/|t|$, use $|\sin(lt)|\le l|t|$ first and sum by parts against geometric sums afterward. Apply $f$ to the difference of the stable responses and use~\eqref{embed}. The first lags all test the common pole difference up to sign, and the later ones have small stable powers. Thus
\[
 |p_1-p_2|\sum_{l=b}^m 1/l\le C+O_\tau(D^{-3}\log D).
\]
The harmonic sum diverges, proving the claim. We do not determine the smallest cap allowing every fixed ratio below two.

\paragraph{An obstruction near twice the width.}
For the entire class, including two nondiagonalizable blocks, we also have
\begin{equation}\label{cubic}
 \tau+\tau^2+\tau^3<1
 \quad\Longrightarrow\quad R_{m,D}\le C_\tau e^{-c_\tau D}
 \quad\text{if } m\ge(2-\delta_\tau)D
\end{equation}
for some $\delta_\tau,c_\tau>0$. In the notation of Section~\ref{phase}, put
\[
 q_i(w)=\det(wI-T_i),\quad q_i^*(w)=\det(I-wT_i),\quad
 A_i(w)=v_i^\top(wI-T_i)^{-1}u_i .
\]
The function $q_iA_i/q_i^*$ is analytic near the closed disk, and on the circle its modulus is $|A_i|$ since $q_i/q_i^*=B_i$. By the resolvent estimate in Lemma~\ref{local} and the maximum principle its modulus is at most $2D/(1-\tau)$ inside. At infinity $(A_1-A_2)/2$ agrees with $d/(w-1)$ through order $w^{-m-1}$. Thus
\[
 p_*(w)=\left(d-(w-1)(A_1-A_2)/2\right)
        \frac{q_1(w)q_2(w)}{q_1(1)q_2(1)}
\]
is a polynomial of degree at most $k=2D-m-1$ with $p_*(1)=d$ for $m<2D$.
At $w_0=\tau^2$ every eigenvalue obeys
\[
 \left|\frac{w_0-\lambda}{1-\lambda}\right|\le\tau,\qquad
 \left|\frac{1-w_0\lambda}{1-\lambda}\right|\le1+\tau+\tau^2 .
\]
For the first inequality subtract the squared numerator from $\tau^2|1-\lambda|^2$ to get $(1-\tau^2)(\tau^2-|\lambda|^2)$. The second follows by adding $\lambda(1-w_0)/(1-\lambda)$ to one. Under the strict condition in~\eqref{cubic}, compactness supplies a fixed interval inside $(0,1)$ about $w_0$, of length $\ell_\tau>0$, where $q_1q_2,q_1^*q_2,q_2^*q_1$ divided by $q_1(1)q_2(1)$ all have modulus at most $\theta_\tau^D$ for some $\theta_\tau<1$. Hence $|p_*|\le C_\tau D\theta_\tau^D$ there. Interpolating at $k+1$ equally spaced points as in Section~\ref{analysis} costs at most $(2e/\ell_\tau)^k$ to evaluate at one. For $k=0$ use one point. This proves~\eqref{cubic} by taking $\delta_\tau$ sufficiently small.

\paragraph{Strict contraction at a finite test lag.}
In either minimal example choose a test lag $J$ for which the gap is bounded below and $J$ is proportional to $m$. Multiply both full transitions by $\exp(-1/J)$. Training agreement is preserved exactly, and the impulse gap at $J$ is multiplied by $e^{-1}$. Both limiting coefficients become zero. The full stability margin in this consequence shrinks with the horizon. A fixed full operator norm strictly below one would yield exponential decay regardless of dimension.

\section{Finite checks and numerical limitations}\label{numerics}

\subsection{A width-49 pair}

The sufficient asymptotic constants in Section~\ref{tinycap} can yield very long delays. To test whether the effect can occur at shorter lengths we ran a separate exploratory comparison. It gives two minimal width-49 models, with stable caps $1/2$ and zero, agreeing exactly on every input through length 65. Their limiting responses are about $0.14314007$ and $7.76\cdot10^{-21}$. The signed impulse gap first exceeds $0.05$ at lag 107, where it is about $0.053419$. At lag 128 it is $0.138964\ldots$, which rounds to $0.1390$ in Figure~\ref{curve}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.098cm,y=.235cm,font=\small]
 \fill[ink!6] (0,-.7) rectangle (64,15);
 \foreach \y/\labely in {0/0,5/0.05,10/0.10,15/0.15}{
  \draw[gray!34] (0,\y)--(128,\y);
  \node[left] at (0,\y) {\labely};
 }
 \node[anchor=south west,ink] at (0,15.4) {Signed impulse gap};
 \foreach \x in {0,32,64,96,128} \node[below] at (\x,-.95) {\x};
 \node[below] at (64,-2.65) {Lag $j$};
 \draw[ink!70,dashed] (64,-.7)--(64,15);
 \node[align=center,ink] at (32,8.5) {Identical responses\\on the observed lags};
 \draw[ink,line width=1.3pt,line join=round] plot coordinates {(0,0.00000000) (1,0.00000000) (2,0.00000000) (3,0.00000000) (4,0.00000000) (5,0.00000000) (6,0.00000000) (7,0.00000000) (8,0.00000000) (9,0.00000000) (10,0.00000000) (11,0.00000000) (12,0.00000000) (13,0.00000000) (14,0.00000000) (15,0.00000000) (16,0.00000000) (17,0.00000000) (18,0.00000000) (19,0.00000000) (20,0.00000000) (21,0.00000000) (22,0.00000000) (23,0.00000000) (24,0.00000000) (25,0.00000000) (26,0.00000000) (27,0.00000000) (28,0.00000000) (29,0.00000000) (30,0.00000000) (31,0.00000000) (32,0.00000000) (33,0.00000000) (34,0.00000000) (35,0.00000000) (36,0.00000000) (37,0.00000000) (38,0.00000000) (39,0.00000000) (40,0.00000000) (41,0.00000000) (42,0.00000000) (43,0.00000000) (44,0.00000000) (45,0.00000000) (46,0.00000000) (47,0.00000000) (48,0.00000000) (49,0.00000000) (50,0.00000000) (51,0.00000000) (52,0.00000000) (53,0.00000000) (54,0.00000000) (55,0.00000000) (56,0.00000000) (57,0.00000000) (58,0.00000000) (59,0.00000000) (60,0.00000000) (61,0.00000000) (62,0.00000000) (63,0.00000000) (64,0.00000000) (65,0.00000000) (66,0.00000007) (67,0.00000052) (68,0.00000265) (69,0.00001050) (70,0.00003434) (71,0.00009643) (72,0.00023853) (73,0.00052942) (74,0.00106847) (75,0.00197995) (76,0.00339258) (77,0.00540051) (78,0.00800650) (79,0.01105417) (80,0.01416317) (81,0.01668680) (82,0.01771352) (83,0.01613170) (84,0.01076894) (85,0.00060550) (86,-0.01495298) (87,-0.03577200) (88,-0.06069309) (89,-0.08729100) (90,-0.11172521) (91,-0.12871878) (92,-0.13168346) (93,-0.11299186) (94,-0.06437969) (95,0.02255524) (96,0.15580216) (97,0.34238519) (98,0.58786029) (99,0.89590505) (100,1.26803483) (101,1.70346462) (102,2.19912198) (103,2.74980220) (104,3.34844577) (105,3.98650949) (106,4.65439822) (107,5.34192292) (108,6.03875260) (109,6.73483254) (110,7.42074700) (111,8.08801180) (112,8.72928897) (113,9.33852210) (114,9.91099663) (115,10.44333300) (116,10.93342389) (117,11.38032779) (118,11.78413173) (119,12.14579538) (120,12.46698730) (121,12.74992263) (122,12.99720934) (123,13.21170838) (124,13.39641113) (125,13.55433602) (126,13.68844458) (127,13.80157644) (128,13.89640182)};
 \fill[rust] (107,5.341923) circle (2.1pt);
 \node[above left,rust] at (107,5.341923) {$107,\ 0.0534$};
 \fill[rust] (128,13.89640) circle (2.1pt);
 \node[above left,rust] at (128,13.89640) {$128,\ 0.1390$};
\end{tikzpicture}
\caption{Difference between the two impulse responses, with adjacent integer lags joined. The first unobserved gap, about $4.98\cdot10^{-11}$ at lag 65, is below plotting resolution. The curve dips to $-0.00132$ near lag 92 before rising. Lag zero counts as the first step. The selected example was independently reconstructed using rational arithmetic.}\label{curve}
\end{figure}

Here is an explicit recipe. Use $m=64$, $D=48$, $\delta=2^{-64}$, $x=e_0$, $T=(I/2+S_D)(I+S_D/2)^{-1}$, and
\[
 v_i=[z^{47-i}]\frac{((2+z)/3)^{32}}{1-z}.
\]
Let $A$ have rows $(T^j x)^\top$ at $j=0,48,49,\ldots,64$ in that order. Set $d=(1,1-\delta,\ldots,1-\delta)^\top$ and $w=v+A^\top(AA^\top)^{-1}(d-Av)$. Write $F_j=w^\top T^jx$, $y_i=1-\delta-F_i$ for $i<D$, extending $y$ by zero. With
\[
 p=\frac1{1+\max(\|x\|\|w\|,\|y\|)},\qquad
 h^{(1)}_j=p(1-F_j),\qquad h^{(2)}_j=p(\delta+y_j),
\]
the second block is $S_D$ with initial direction $e_0$. The norm budget of Section~\ref{twomodels} applies. All equations before normalization are rational. The reproduction kit checks nonsingularity, nonzero terminal coefficients, unit normalization, all 4,225 entries of the training convolution matrices and the two gap thresholds. The largest absolute shared training coefficient is below $1.167\cdot10^{-5}$. Only lag zero vanishes exactly.

\paragraph{How the example was selected.}
After the original checks we specified 48 further cases before evaluating them. We used $m=32,64$, $D/m=5/8,3/4$, $\tau=1/2,3/4,7/8$ and four fixed methods. Two use the lazy shift of Section~\ref{tinycap}, with a translated interpolation window or a least-distance correction to the readout. Two use the M\"obius shift, with the one-coordinate input above or with two binomially smoothed half-power factors. All 48 gave exact minimal pairs. The target was an absolute impulse gap at least $0.05$ by lag $5m$. A secondary goal was maximum absolute training coefficient at most $10^{-3}$. Selection favored lower cap, then higher realized ratio, then smaller maximum prefix magnitude among passing cases.

\begin{center}
\begin{tabular}{lrrr}
\toprule
Method & Cases & Gap reached & Both goals\\
\midrule
Lazy interpolation &12&2&2\\
Lazy projection &12&7&4\\
M\"obius projection &12&7&5\\
M\"obius balanced factors &12&8&6\\
\bottomrule
\end{tabular}
\end{center}

At cap $1/2$ neither tested size with $D/m=5/8$ met the gap target under any method. The selected solution has a 2,382-bit common denominator for the rational readout. Ordinary binary64 propagation reversed the sign of all 17 flat terms of the first response in one implementation and 11 in the independent reconstruction. Absolute disagreement can be tiny even when relative errors are severe. The mathematical equality comes from rational equations with a shared algebraic normalization.

\subsection{Additional checks}

For $N=8,16,32,64,128,256$ and $\tau=1/4,1/2,3/4$, the three exact zero-prefix constructions in Sections~\ref{basics} and~\ref{construct} passed all 4,536 observed-position checks, counting the nilpotent case once per cap. The following values are attained permanent coefficients at $N=256$. The M\"obius column uses explicit factors $(1-z)^{-1/2}((1+\tau z)/(1+\tau))^u$ with exponents summing to $N-1$ and differing by one, as permitted by~\eqref{idealconstruct}. It reports a feasible value, with no assertion of finite-width optimality.
\begin{center}
\begin{tabular}{crrr}
\toprule
$\tau$ & Scaled orthogonal & Nilpotent & M\"obius\\
\midrule
$1/4$&$2.9833\cdot10^{-154}$&0.261025&0.359086\\
$1/2$&$1.7272\cdot10^{-77}$&0.261025&0.369297\\
$3/4$&$1.3824\cdot10^{-32}$&0.261025&0.374022\\
\bottomrule
\end{tabular}
\end{center}

A lazy shift with flat vectors supplied a comparison at nonzero error. For $L=\lfloor\tau(N-1)/2\rfloor$ one of the 18 planned cases had $L=0$ and was unavailable. The separate run with $L=1$ is labeled in the archive. At $N=256$, $\tau=1/2$, the lazy case attained $0.331586$ with maximum absolute training coefficient below $9.45\cdot10^{-20}$. Across the prescribed lazy cases binary64 erased 53 nonzero training terms and reversed 100 signs.

All 540 seeded triangular contractions passed exact checks of the rational decompositions, with 9,180 complex probes at high precision. Nine finite projection tests checked the recurrence and the two evaluations of observed moments. Three of 288 binary64 probes exceeded the planned $10^{-10}$ error threshold, all in a single case near $z=-1$. These tests check finite identities. They do not establish the asymptotic factorization cost. The initial nine exact paired examples used the elementary interpolation method at very large caps close to one. Their test lags ranged from $2^{33}$ to $2^{88}$. Each certified gap exceeded $0.24$, while direct binary64 evaluation of the first system had relative error at least $1/2$ at all 672 nonzero training positions. This motivated the separate finite comparison above.

Separately, we split~\eqref{split} over the rationals at $\tau=3/4$ in 12 cases of pole order $5,8,15,24$. Both the signed construction and the positive version with a reserved state agreed exactly through the chosen lag and differed at the next lag in all 24 pairs. Binary64 produced 14 spurious nonzero outputs in the positive examples. A further 8,700 signed configurations checked the local bounds used in Theorem~\ref{half}, including 348 flat witnesses. No error exceeded the $10^{-90}$ tolerance at 130 digits. These are deterministic tests with shared components.

We also checked the construction of Appendix~\ref{normalappendix} on ten spectra at caps $3/5,\tau_*,2/3$. Nineteen finite cases covered 496 training lags. The checks included independent quadratures of the potential, two residue evaluations at each of 179 poles, real state propagation and a sign reversal control. At $D=56$, $m=63$ the polynomial has degree 39. The first nonzero gap occurs at lag $112-39=73$ and is about $9.57\cdot10^{-34}$. Binary64 returned zero there. The limiting gap is about $0.13884$. Quadrature at 95 digits and the remaining checks at 150 digits passed their stated tolerances. Finite examples below the threshold are compatible with exponential decay as the width grows.

\section{Scope}

These results concern worst-case response identification under zero-state resets. The sharp logarithmic coefficient describes a neighborhood of zero and the sharp paired coefficient describes the approach to the length needed for exact identification. No finite-precision guarantee follows from the rational constructions. The model allows nondiagonal stable dynamics, independent input and readout, and one permanent mode. It excludes nonlinear activations, input-dependent transitions and observation of the hidden state. The results do not predict the model selected by training or demonstrate failures in a deployed language model. Determining the critical cap when neither stable block is required to be normal and determining the exact testing exponent at a fixed small effect remain open.

\clearpage\appendix
\section{The spectral threshold with one normal block}\label{normalappendix}

Consider two systems whose coefficients agree at lags $0,\ldots,m$.
Let $\Delta^{\rm n}_{m,D}$ be the largest \emph{full} gap $|p_1-p_2|$
when at least one of the two real stable blocks is normal. We allow
complex conjugate eigenvalues. The other stable block may be any
contraction satisfying the spectral cap. Put
\[
 b_*=(9+6\sqrt3)^{-1/2},\qquad t_*=\frac{1-b_*}{1+b_*}=\tau_*.
\]

\begin{theorem}[One normal stable block]\label{normalcap}
Fix $0<\tau<1$. For $m<2D$ write
$k=2D-m-1$ and $h=1+\log(2D/(k+1))$.
If $\tau\ge t_*$, then uniformly in $D,m$,
\begin{equation}\label{normalrate}
 (\Delta^{\rm n}_{m,D})^{-1}
 =\frac{1}{2\pi}\log\frac{2D}{k+1}+O_\tau(\log(eh)),
 \qquad (\Delta^{\rm n}_{m,D})^{-1}\asymp_\tau h.
\end{equation}
Still assuming $\tau\ge t_*$, for every limiting ratio $m/D\to\sigma\in(1,2)$ there are minimal pairs
with one normal stable block, positive persistent coefficients, $h_0=0$,
and constants $c,C>0$ such that for all sufficiently large $D$,
\begin{align*}
 h^{(1)}_j&=h^{(2)}_j,\qquad |h^{(1)}_j|\le e^{-cD}\quad(0\le j\le m),\\
 p_1-p_2&\ge c,\qquad h^{(1)}_j-h^{(2)}_j\ge c\quad(j\ge CD).
\end{align*}

If $\tau<t_*$, there are $a,c,\delta>0$ and $D_0$ depending only on
$\tau$ such that for $D\ge D_0$ and $0\le k\le\delta D$,
\begin{equation}\label{normalsmall}
 |p_1-p_2|\le e^{-cD}
\end{equation}
whenever at least one stable block admits a complex diagonalization
$S\Lambda S^{-1}$ with $\|S\|\|S^{-1}\|\le e^{aD}$.
This includes a normal block.
\end{theorem}

Thus $t_*$ is the least cap allowing a nonvanishing gap at every fixed
limiting ratio in $(1,2)$ with one normal block. Below $t_*$,
\eqref{normalsmall} applies in particular at each fixed limiting ratio
in $(2-\delta,2)$, even with a diagonalizing condition number $e^{o(D)}$
on one side. If $m/D\to2$ the gap tends to zero at every fixed cap,
by~\eqref{halfcost} and exact identification for $m\ge2D$.
The restriction on one block is important in the necessity argument.

\subsection{A measure on a circular arc}

The same measure will control the construction and the obstruction.
For a probability $\nu$ on the closed disk of radius $t<1$ set
\[
 L_\nu(w)=\int\log\frac{|w-\lambda|}{|1-\lambda|}\,\dd\nu(\lambda).
\]
We work with $1/2\le t\le t_*$. Write
\[
 \beta=\frac{1-t}{1+t},\qquad
 \xi=\beta\frac{t+w}{t-w},\qquad
 w=t\frac{\xi-\beta}{\xi+\beta}.
\]
The capped disk maps to the closed right half-plane with $w=t$
sent to infinity. The points $w=1,\infty$ map to $-1,-\beta$.
Let $r=\sqrt3$, $s=1/r$, $L=r\beta$, and $E=\ii[-L,L]$.
The image of $E$ in the $w$-plane is the arc of radius $t$
through $-t$ with endpoints $t e^{\pm\ii\pi/3}$. Its angular length is $4\pi/3$.

Define a probability $\mu$ on $[-L,L]$ by sending $\theta$ to
$x=L\sin\theta$ in the signed measure
\[
 \left(2\frac{1-s^2}{1+2s\cos\theta+s^2}-1\right)
 \frac{\dd\theta}{2\pi},\qquad 0\le\theta<2\pi .
\]
Indeed, the Poisson factor has mean one. Its average over the two
preimages with opposite cosines is
\[
 \frac{(1-s^2)(1+s^2)}
 {(1+s^2)^2-4s^2\cos^2\theta}\ge\frac12.
\]
The excess over $1/2$ is comparable to $\cos^2\theta$.
Dividing by the Jacobian $L|\cos\theta|$ shows that $\mu$ is even
and has density
\[
 \frac{\sqrt{3\beta^2-x^2}}{\pi(\beta^2+x^2)}\qquad (|x|\le L).
\]
This is the equilibrium measure in Dubickas and Pritsker~\cite[preprint, Theorem~2.1, (2.7)]{dubpri} with exponent two, scaled by $\beta$. The corresponding angular law also appears in the circular Jacobi ensemble of Bourgade, Nikeghbali and Rouault~\cite[preprint, Sec.~5.1.1]{bnr} with real parameter one. We use the measure to control both the cost of realizing the moments and the obstruction for smaller caps.
Let $\nu_\circ$ be the law of $w$ corresponding to $\xi=\ii x$.
Its logarithmic potential is continuous, since its density on a
smooth circular arc is bounded and the integral of the logarithmic
singularity over a shrinking subarc tends uniformly to zero.

Off $E$ and away from $\xi=-\beta$ write $\xi=(L/2)(z-z^{-1})$ with $|z|>1$.
There is exactly one such root since the two roots have product $-1$
and points of the unit circle map to $E$. Define
\[
 B(\xi)=2\log\left|\frac{rz+1}{z+r}\right|-\log|z|,
 \qquad B|_E=0.
\]
We claim that for $w\ne t$ in the capped disk,
\begin{equation}\label{normalpotential}
 L_{\delta_t}(w)+L_{\nu_\circ}(w)=B(\xi)-B(-1).
\end{equation}
Here $\delta_t$ denotes unit mass at $t$. Substitution of $w$ shows
that the left side is the following expression minus its value at $-1$,
\[
 \int\log|\xi-\ii x|\,\dd\mu(x)-2\log|\xi+\beta|.
\]
To compute it, use
\[
 \xi-\ii L\sin\theta=\frac{L}{2z}(z-e^{\ii\theta})(z+e^{-\ii\theta}),
 \qquad
 \xi+\beta=\frac{L}{2z}(z+r)(z-s).
\]
The two log factors in the first product have Poisson averages at $-s$
equal to $\log|z+s|$ and $\log|z-s|$, and uniform averages $\log|z|$.
This follows by harmonicity in the disk and symmetry of the Poisson
density. Hence the integral equals
\[
 \log(L/2)-3\log|z|+2\log|z+s|+2\log|z-s|.
\]
After subtraction, this proves \eqref{normalpotential} off the slit.
It extends to the slit by continuity, since the quotient in $B$
has unit modulus for either boundary preimage.

Let $-R$ be the preimage of $-1$, so $R>r$ and
$R-R^{-1}=2/L$. Then
\[
 B(-1)=2\log\frac{Rr-1}{R-r}-\log R .
\]
With $X=\sqrt R$, equality to zero is equivalent to
\[
 X^3-rX^2-rX+1=(X+1)(X^2-(r+1)X+1)=0.
\]
This gives $R+R^{-1}=2+2\sqrt3$, hence $\beta^{-2}=9+6\sqrt3$.
Since $R$ decreases with $\beta$ and $(Rr-1)/(R-r)$ decreases
with $R$, we obtain
\begin{equation}\label{normalsign}
 B(-1)=0\quad(t=t_*),\qquad B(-1)>0\quad(1/2\le t<t_*).
\end{equation}

\subsection{A discrete spectrum at the endpoint}

Take $t=t_*$. At this choice the potential in \eqref{normalpotential}
vanishes everywhere on the arc. Place $D$ roots at $t$ for the first
block. For the second use the equal-mass centroid method~\cite[Method 1]{lt}, with the off-interval logarithmic inequality as in~\cite[Lemma 2.4]{bh}. Split $[-L,L]$ into successive intervals $I_j$
of $\mu$-mass $1/D$, write $\ell_j=|I_j|$, and take
\[
 x_j=D\int_{I_j}x\,\dd\mu(x),\qquad
 \lambda_j=t\frac{\ii x_j-\beta}{\ii x_j+\beta},\qquad
 Q(w)=(w-t)^D\prod_{j=1}^D(w-\lambda_j),\qquad G(w)=\frac{Q(1)}{Q(w)} .
\]
The nodes are distinct and conjugation symmetric. We need two bounds,
for the simple residues and for the unit circle.

\begin{lemma}\label{normaldiscrete}
There are absolute constants $C,c_0>0$ such that
\[
 \left|\operatorname*{Res}_{w=\lambda_j}G(w)\right|\le C\ell_j,
 \qquad |G(w)|\le e^{-c_0D|1-w|^2}\quad (|w|=1)
\]
where the circle bound holds for all sufficiently large $D$.
\end{lemma}
\begin{proof}
Fix $j$. On every other interval $I_i$ the function $\log|x_j-x|$ is concave. Hence
\[
 \log|x_j-x_i|\ge D\int_{I_i}\log|x_j-x|\,\dd\mu(x)\quad (i\ne j).
\]
For the smooth function $\log|-1-\ii x|$ the absolute error of replacing each cell average by its centroid value is $O(\ell_i)$ by the mean value theorem. These errors sum to $O(1)$.

In the product $Q(w)/Q(1)$ the factor $\xi-\ii x_j$
vanishes at $\lambda_j$. Removing $w-\lambda_j$ replaces this factor by
$\xi'(\lambda_j)$ there, whose modulus is bounded above and below on
the arc. More explicitly,
\begin{align*}
 \log\frac{|Q'(\lambda_j)|}{|Q(1)|}
 &=\log|\xi'(\lambda_j)|+\sum_{i\ne j}\log|x_j-x_i|
   -\sum_{i=1}^D\log|-1-\ii x_i|\\
 &\quad +2D\log\frac{1-\beta}{|\ii x_j+\beta|}.
\end{align*}
Subtract $D$ times \eqref{normalpotential} at $\lambda_j$, which is
zero. The preceding quadrature error is bounded below, and the missing cell
average $D\int_{I_j}\log|x_j-x|\,\dd\mu(x)$ is at most $\log\ell_j$.
Thus the displayed expression is at least $-\log\ell_j-O(1)$,
proving the residue bound.

For the circle, pair two copies of $t$ with each nonreal pair
$t e^{\pm\ii\theta}$, and one copy with $-t$ if present.
With $c=\cos\theta$, the coefficient of $v^n$ in
$((1-v)^2(1-2cv+v^2))^{-1}$ is
\[
 \frac{n+2-\sin((n+2)\theta)/\sin\theta}{2(1-c)}\ge0 .
\]
Subtract the two quadratic reciprocals and divide by $2(1-c)v$
to get this identity. The sine quotient is a sum of $n+2$ unit phases.
Substitution $v=tz$ and normalization at $z=1$ therefore give a
probability generating function. The remaining pair, when present,
gives $(1-t^2)/(1-t^2z^2)$. On the unit circle the product at
$z=1/w$ has modulus $|G(w)|$. A fixed fraction of the conjugate pairs
have cosines in a compact subinterval of $(-1,1)$ for large $D$,
by choosing a fixed interval strictly inside $(0,L)$ of positive
$\mu$-mass. In these factors the probabilities at zero and one are
bounded below. For each such factor use
\[
 \left|\sum_{n\ge0}p_nz^n\right|^2
 =1-\sum_{i<j}p_i p_j|z^i-z^j|^2 .
\]
Keeping the term $(0,1)$ and multiplying proves the Gaussian bound.
\end{proof}

\subsection{A polynomial taper and the full gap}

We now construct a real polynomial $V$ of degree at most $k$ with
$V(1)=1$. The rational function
\[
 A(w)=\frac{1-G(w)V(w)}{w-1}
\]
is regular at one and proper. Since $GV=O(w^{-m-1})$ at infinity,
the coefficients of $w^{-j-1}$ in $A$ are one for $0\le j\le m$.
Split $A$ into its principal part at $t$ and the sum of the simple
parts at the $\lambda_j$. Denote their respective moment sequences by
$s_{1,j}$ and $s_{2,j}$. We will obtain stable realizations with
products of vector norms bounded by
\begin{equation}\label{normalcost}
 M_1\le \frac{1}{2\pi}\log\frac{2D}{k+1}+O(\log(eh)),
 \qquad M_2\le C e^{-c k}.
\end{equation}

Write $P_0(w)=(1+w)/2$. On the arc containing the nodes,
$|P_0|\le\eta<1$. Set $q=\lceil C_0 h\rceil$ for a large fixed $C_0$.
When $k<8(q+1)$ take $V=P_0^k$. Otherwise define
\begin{align*}
 n&=\left\lfloor\frac{k}{2(q+1)}\right\rfloor,\qquad
 l=\lfloor k/2\rfloor,\qquad \lambda=\delta\sqrt{D/n},\\
 f(w)&=(w-1)P_0(w)^q,\qquad
 V(w)=\frac{P_0(w)^l}{n}\sum_{j=0}^{n-1}(1+\lambda f(w))^j .
\end{align*}
Here $4\le n\le D$, $l+(n-1)(q+1)\le k$, and the normalization holds.
Take $\delta$ in a fixed interval $[\delta_0/2,\delta_0]$ with
$\delta_0>0$ sufficiently small. We may exclude finitely many values at
each width and horizon to ensure $V$ is nonzero at every pole, since
the values at $\delta=0$ are nonzero. In the second case,
\[
 |V(\lambda_i)|\le\exp\{-l|\log\eta|+2n\lambda\eta^q\}
 \le C e^{-c k}.
\]
Indeed $n\lambda/k\le\delta\sqrt{D/k}\le\delta e^{h/2}$.
Choose $C_0$ first, then $\delta_0$ small. The first case has this
decay directly.

The second principal part has residues
$a_i=-V(\lambda_i)\operatorname*{Res}_{w=\lambda_i}G(w)/(\lambda_i-1)$.
Lemma~\ref{normaldiscrete} gives $\sum_i|a_i|\le C e^{-c k}$
since $\sum_i\ell_i=2L$. For a conjugate pair of residues use
multiplication by $\lambda_i$ on the real plane identified with $\C$,
input $1$ and readout $z\mapsto 2\Rea(a_i z)$. This gives
$2\Rea(a_i\lambda_i^j)$ at cost $2|a_i|$. A real node uses one scalar
coordinate. Balance the norms within each pair before concatenation.
This gives a real normal block of dimension $D$ and proves the second
bound in \eqref{normalcost}.

For the first part estimate the full circle functional
$\oint A(w)g(w)\dd w/(2\pi\ii)$ on polynomials $g$, then subtract
the atomic measure at the simple poles. Put $u=|1-w|$ on the circle.
In the geometric sum case $|f|\le u$ and $|\Rea f|\le(q+1)u^2$,
by subtracting $w-1$ and telescoping the powers in $P_0^q-1$.
For every $0\le j\le n$, Lemma~\ref{normaldiscrete} gives
\[
 |G(w)(1+\lambda f(w))^j|
 \le\exp\{(-c_0D+n\lambda(q+1)+n\lambda^2/2)u^2\}
 \le e^{-c_0Du^2/2}.
\]
Here $n\lambda^2/D=\delta^2$ and
$n\lambda(q+1)/D\le C\delta\sqrt{h e^{1-h}}$.
The same Gaussian bound for $|GV|$ holds for the simpler $P_0^k$.
In both cases $|(GV)'|=O(D)$ on the circle.
Indeed $|G'/G|\le 2D/(1-t)$, the outer power costs $O(D)$,
and differentiating each positive inner power uses the bound for
$j-1$ together with $|f'|\le q+1$. In the geometric case, for
$0<u\le D^{-1/2}$ we also have
\[
 |GV|\le\min\{1,C/(n\lambda u)\}.
\]
The first bound follows by averaging. The geometric identity and the
bounds at $j=0,n$ give the second, since
$|f|/u=(1-u^2/4)^{q/2}$ is bounded below for $q=O(1+\log D)$.

Subtract $1/(w-1-1/D)$ from $A(w)$ in the full circle integral,
which leaves all moments unchanged. For $w=e^{\ii x}$, $|x|\le1/D$,
the derivative bound and $GV(1)=1$ give an $O(1)$ integrated cost.
On the rest of the circle the simple fraction difference costs
$O(1/(Dx^2))$ pointwise, hence $O(1)$ in total. The remaining term
$|GV|/u$ integrates to $O(1)$ for $u\ge D^{-1/2}$ by the Gaussian.
On the intermediate arc use $1/u=1/|x|+O(|x|)$. For the geometric case
the two sides together, with the factor $1/(2\pi)$, cost at most
\[
 \frac1\pi\int_{1/D}^{\pi}\min\{1,C/(n\lambda x)\}\frac{\dd x}{x}
 +O(1)
 \le\frac1\pi\log\frac{D}{n\lambda}+O(1)
 =\frac{1}{2\pi}\log\frac{2D}{k+1}+O(\log(eh)).
\]
The last equality uses $n\asymp k/(q+1)$ and the positive lower
bound on $\delta$. For the simpler taper the intermediate arc costs
at most $(2\pi)^{-1}\log D+O(1)$ and $\log(k+1)=O(\log(eh))$.
Subtracting the simple-pole measure costs only $O(1)$.
The single-pole realization of Section~\ref{twomodels}, with norm
product bounded by the total variation, now gives the first part
on the contraction $(tI+S_D)(I+tS_D)^{-1}$. This proves
\eqref{normalcost}. Only the large widths needed the Gaussian.
At finitely many smaller widths the same formula with $V=P_0^k$
has finite cost and nonzero pole coefficients, so increasing the
constant suffices.

Take $d=(1/2+\max(M_1,M_2))^{-1}$ and form the two responses
\[
 h^{(1)}_j=d/2-ds_{1,j},\qquad
 h^{(2)}_j=-d/2+ds_{2,j}.
\]
Each sum of absolute persistent coefficient and stable norm product
is at most one. The unit-vector rescaling in Section~\ref{twomodels}
therefore applies. Since $s_{1,j}+s_{2,j}=1$ through $m$, this
realizes full gap $d$. Since $\Delta^{\rm n}_{m,D}\le 2R_{m,D}$,
the bound~\eqref{halfcost} for the half difference gives the
reverse bound in \eqref{normalrate}. In particular
the coefficient $1/(2\pi)$ concerns the reciprocal of the full gap.

For $m/D\to\sigma\in(1,2)$ use $D-1$ stable dimensions in the
construction. The new slack grows linearly in $D$. The first cost
is bounded and every $|s_{2,j}|$ is exponentially small. Keep the
stable terms with a sufficiently small fixed $d>0$. Choose
$p_2\in[e^{-D},2e^{-D}]$ with $a_0=p_2+ds_{2,0}\ne0$, and set
$p_1=p_2+d$. Add one zero eigenvalue to each block with response
$-a_0$ at lag zero and zero thereafter. This costs $|a_0|$ and
preserves normality of the second block. The budgets hold with slack.
All poles have their full orders, including the new pole at zero in
the Cauchy transform and the simple pole at one. Thus both realizations
are minimal by the denominator degree. The vanishing initial inner
product permits alignment to any prescribed orthonormal input and
readout pair by orthogonal changes of basis.

For completeness, the normal block decays at least as fast as $t^j$
in operator norm. On the first block the coefficients through degree
$D-2$ of $((t+z)/(1+tz))^j$ determine the power of its shift.
On any fixed circle $|z|=\rho<1$ with $\rho>0$ the modulus is bounded
by $\theta^j$ for some $\theta<1$. Cauchy's estimate bounds the power
norm by $D\rho^{-D}\theta^j$, exponentially small for all $j\ge CD$
with $C$ large. This proves the claimed late separation.

\subsection{Why a conditioned block imposes a potential constraint}

We prove \eqref{normalsmall} for $1/2\le t=\tau<t_*$. Smaller caps
follow by inclusion in the class at $1/2$. Suppose there were a sequence
with $D\to\infty$, $k=o(D)$, $|p_2-p_1|\ge e^{-o(D)}$ and the second
block diagonalizable with condition number $e^{o(D)}$. Swap the blocks
as needed. Write $d=p_2-p_1$ and let $F_i(w)$ be the stable Cauchy
transform $c_{i,\rm st}^{\top}(wI-T_i)^{-1}b_{i,\rm st}$.
Use the full characteristic polynomials, including algebraic
multiplicities, and put
\[
 q_i(w)=\frac{\det(wI-T_i)}{\det(I-T_i)},\qquad
 p_D(w)=\big(d-(w-1)(F_1(w)-F_2(w))\big)q_1(w)q_2(w).
\]
The polynomial $p_D$ satisfies $p_D(1)=d$ and $\deg p_D\le k$,
since initial agreement makes the bracket $O(w^{-m-1})$ at infinity.

Pass to weak limits $\nu_i$ of the empirical eigenvalue probabilities
on the compact capped disk. They are conjugation symmetric. Put
$H=L_{\nu_1}+L_{\nu_2}$ and $K=\operatorname{supp}\nu_2$. We claim
\begin{equation}\label{normalconstraint}
 H(w)\ge0\qquad(w\in K).
\end{equation}
If $H(w_0)<0$ at some $w_0\in K$, then on a fixed disk about $w_0$
inside the open unit disk, $|q_1q_2|\le e^{-cD}$ for large $D$.
Indeed along any $w_D\to w_0$ the upper limit of
$D^{-1}\log|q_1(w_D)q_2(w_D)|$ is at most $H(w_0)$.
Truncate each log singularity from below at $-M$, pass to the limit in
the continuous kernels and let $M\to\infty$. This joint upper-limit
bound implies the asserted local estimate.

Choose a circle centered at $w_0$ with radius between half and three
quarters of the disk radius. We can require its distance from every
second-block eigenvalue to be at least $D^{-2}$ and simultaneously
$\min |p_D|\ge |d|e^{-O(k)}$ on the circle. Indeed the distance
exclusions discard at most $2/D$ in radial length. For any root
$\zeta$ of $p_D$ the integral over the remaining radii $v$ of
\[
 \lgp\frac{|1-\zeta|}{\big|v-|w_0-\zeta|\big|}
\]
is uniformly bounded by local log integrability for bounded roots
and a bounded ratio for large roots. Sum these bounds over the roots,
choose a radius by averaging, and factor $p_D(w)/p_D(1)$.
This proves the lower estimate on the whole circle.

On this circle $|F_2|\le D^2 e^{o(D)}$ by the diagonalization
and the unit vector bounds. Consequently
\[
 p_D+(w-1)(q_1F_1)q_2=q_1q_2\big(d+(w-1)F_2\big)
\]
is exponentially small there. By Rouch\'e's theorem $p_D$ and
$-(w-1)(q_1F_1)q_2$ have the same number of zeros inside.
The latter polynomial contains every zero of $q_2$ there, counted
with multiplicity. The fixed open disk of half the original radius has
positive $\nu_2$-mass, hence at least a fixed positive fraction of the
$D$ eigenvalues eventually lie inside. This contradicts $\deg p_D=o(D)$.
It proves \eqref{normalconstraint} and in particular $\nu_2$ has no
atoms. The estimate of $F_2$ is the step using spectral conditioning.

\subsection{The obstruction below the threshold}

In the same coordinates as \eqref{normalpotential} we have
\begin{equation}\label{normalbarrier}
 B(\xi)\le-\lgp|\xi|\qquad(\Rea\xi\ge0).
\end{equation}
On the slit this holds directly. Off the slit $\Rea z\ge0$, and
for $\rho=|z|>1$ the squared quotient in $B$ is
\[
 \frac{3\rho^2+1+2r\Rea z}{\rho^2+3+2r\Rea z}
 \le\frac{3\rho^2+1}{\rho^2+3}\le\min\{\rho,3\}.
\]
The inequality with $\rho$ follows from $(\rho-1)^3\ge0$.
This gives $B\le0$. If $|\xi|\ge1$, the bound
$|\xi|\le (L/2)(\rho+\rho^{-1})$ with $L\le1/\sqrt3$ forces
$\rho>3$. Hence $|\xi|e^{B(\xi)}\le(3L/2)(1+\rho^{-2})
\le5/(3\sqrt3)<1$, proving \eqref{normalbarrier}.

For $w\ne t$ in the capped disk, write
$y=\beta(t+\lambda)/(t-\lambda)$. Then
\[
 \frac{w-\lambda}{1-\lambda}\frac{1-t}{w-t}
 =\frac{\xi-y}{-1-y},
\]
taking the right side as one for $\lambda=t$.
For a finite conjugate pair $y,\bar y$ the mean of the squared
numerator moduli is
\[
 |\xi|^2+|y|^2-2\Rea\xi\Rea y\le \max(1,|\xi|^2)|1+y|^2.
\]
The geometric mean is no larger. Conjugation symmetry therefore gives
$L_{\nu_1}(w)-L_{\delta_t}(w)\le\lgp|\xi|$.
Combining \eqref{normalpotential}, \eqref{normalsign} and
\eqref{normalbarrier} yields
\[
 L_{\nu_1}(w)+L_{\nu_\circ}(w)\le-B(-1)<0.
\]
By \eqref{normalconstraint} it follows that
$L_{\nu_2}-L_{\nu_\circ}\ge B(-1)$ on $K\setminus\{t\}$.
If $t\in K$ this also holds there by upper semicontinuity of
$L_{\nu_2}$ and continuity of $L_{\nu_\circ}$, since the atomless
measure $\nu_2$ has no isolated support point.

To finish we give the relevant case of the classical principle of domination~\cite[Theorem 2.8]{saff}. Off $K$ in the finite plane, $L_{\nu_2}$ is harmonic and the continuous reference potential satisfies $\Delta(-L_{\nu_\circ})=-2\pi\nu_\circ\le0$ in the sense of distributions. Thus $L_{\nu_2}-L_{\nu_\circ}$ is superharmonic there even if the reference arc extends outside $K$. At infinity the two logarithmic growth terms cancel, giving a harmonic extension. Its lower boundary
limits from outside $K$ are at least $B(-1)$. To verify this, take a
nearest point $w'\in K$ to an exterior point $w$. For every
$\lambda\in K$, $|w-\lambda|\ge |w'-\lambda|/2$.
On the ball of radius $\sigma$ about $w'$ this costs at most $\log 2$
times its $\nu_2$-mass in the lower comparison of potentials.
These masses tend to zero uniformly as $\sigma\downarrow0$ by
compactness and absence of atoms. Outside that ball the log difference
is $O(|w-w'|/\sigma)$ when $|w-w'|<\sigma/2$.
The reference potential is continuous. This proves the boundary claim
without a regularity assumption on $K$.
The superharmonic minimum principle in the component of the complement
on the sphere containing $1$ now gives
$L_{\nu_2}(1)-L_{\nu_\circ}(1)\ge B(-1)>0$, contrary to normalization.

This excludes the proposed sequence. If the constants in
\eqref{normalsmall} did not exist, taking $a=c=\delta=1/n$ and
$D_0=n$ would supply such a sequence. This proves
Theorem~\ref{normalcap}.

\paragraph{What the obstruction needs from a block.}
The same conclusion holds if the second block is similar, by a change of basis of condition number at most $e^{aD}$, to a block diagonal matrix whose blocks have sizes at most $\xi_0D$, for sufficiently small $a,\xi_0>0$ depending on $\tau$. Individual blocks can be defective. By the same sequential argument it suffices to rule out a sequence with largest block $o(D)$ and condition number $e^{o(D)}$.

Within each invariant subspace orthonormalize the basis columns. For a column block $S_j$ of the change of basis $S$, this multiplies it by $(S_j^*S_j)^{-1/2}$. All singular values of the $S_j$ lie between the extreme singular values of $S$, so the new change of basis has condition number at most the square of the old one. Each diagonal block $T_{2,j}$ is now a contraction.
On a circle of radius $v$ in the same interval $J$ of admissible radii around $w_0$, define, for a block of size $m_j$,
\[
 M_j(v)=\sum_{\lambda\in\sigma(T_{2,j})}
       \log\frac{2}{\big|v-|w_0-\lambda|\big|}.
\]
Then $\log\|(wI-T_{2,j})^{-1}\|\le M_j(v)$ since the other singular values are at most two and the determinant is the product of the eigenvalue distances. Jensen's inequality gives
\[
 \int_J \exp(M_j(v)/(2m_j))\dd v
 \le \frac1{m_j}\sum_\lambda\int_J
       \sqrt{\frac{2}{\big|v-|w_0-\lambda|\big|}}\,\dd v\le C_J .
\]
For fixed $\alpha>0$ the radii where any $M_j$ exceeds $\alpha D$ have total length at most
\[
 C_J\sum_j e^{-\alpha D/(2m_j)}
 \le C_J\sup_{0<s\le\max_j m_j/D} s^{-1}e^{-\alpha/(2s)}=o(1).
\]
Discard these radii before averaging over the roots of $p_D$. With $\alpha<c/2$ for the local bound $|q_1q_2|\le e^{-cD}$, the resulting estimate $|F_2|\le e^{\alpha D+o(D)}$ still gives the same Rouch\'e contradiction. This proves the extension.

\end{document}